%% file: II.tex
\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\newcommand{\Cen}{\binom{2n}{n}}
\newcommand{\SL}{\emph{Seven Lines}}
\providecommand{\paragraph}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\allowdisplaybreaks[1]
\tikzset{base/.style={rectangle,rounded corners=2pt,draw=black!70,align=center,minimum height=12mm,text width=40mm,inner sep=2pt,font=\footnotesize},
ext/.style={base,dashed,draw=citeblue,fill=citeblue!3},
main/.style={base,fill=black!7,line width=0.9pt},
arr/.style={-{Stealth[length=1.6mm]},semithick,draw=black!75}}
\title[Trinomial K3 surfaces and mirror coordinates]{Trinomial K3 surfaces and mirror coordinates}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\date{28 December 2026. Research manuscript (R10)}
\begin{document}
\begin{abstract}
We classify the germs of Picard number nineteen near a boundary of
the four-parameter K3 family attached to three trinomial factors.
Their four mirror coordinates are monomials with torsion phases.
An algebraic divisor projection gives a convergent series for $1/\pi$
at every sufficiently high imaginary quadratic point on every such
germ. We prove nonvanishing in the original transverse direction.
For seven previously parametrized curves we also determine the space
of all moments and the effect of changing cycles.
\end{abstract}
\maketitle
\tableofcontents
\input{master}
\input{reading}

\section{Introduction}
For $T_n(b,c)=[t^n](t^2+bt+c)^n$ consider
\[
 f=\sum_{n\ge0}v^n\prod_{i=1}^3 T_n(1,u_i),\qquad
 J=v\partial_v f .
\]
When the $u_i$ vary on a curve, $J$ holds them fixed before
restriction. This distinction is essential in formulas for $1/\pi$.
The seven curves of \SL{} \cite{SL} provide examples with explicit
modular data. To construct further curves we replace the three
constant terms by a double cover of a quadric. A quotient takes it
to the six-line system of Hosono, Lian, Takagi and Yau \cite{HLTY,HLY}.
We use the mirror coordinates $q_i,q_v$ of \eqref{eq:trinflat}
adapted to the original factors.

\begin{introtheorem}\label{aa}
Choose $m_v>0$, $m_i\ge0$ integral and roots of unity $\epsilon_j$
for $j=1,2,3,v$. Among constant $q_i$, exclude $-1$ and allow $1$
at most once. In the chart \eqref{eq:trinboundary} the prescriptions
\[
 q_j=\epsilon_j s^{m_j},\qquad s=\exp(2\pi i\sigma)
\]
give algebraic curve germs over $\overline{\mathbb Q}$.
Their regular fibres near the boundary have Picard number $19$,
rising to $20$ exactly at imaginary quadratic $\sigma$. The converse
holds for the bounded arcs of Theorem~\ref{thm:trinrays}.
\end{introtheorem}

\begin{introtheorem}\label{ab}
On every germ of Theorem~\ref{aa}, all imaginary quadratic $\sigma$
with sufficiently large imaginary part yield algebraic parameters
and algebraic numbers $\alpha,C$ with $C\ne0$ such that
\[
 \sum_{n\ge0}(n-\alpha)v^n\prod_iT_n(1,u_i)=\frac{C}{\pi}.
\]
The constants are specified by \eqref{eq:projectionCM} and the
nonvanishing of $C$ is quantified in \eqref{eq:nonzero}.
\end{introtheorem}

The proof constructs the weights from algebraic divisor classes
even where no rational parametrization is known. Corollary~\ref{cor:effective} gives a convergent algorithm
on a real family for every denominator $d\ge3$ and every integer
$N\ge9$, with an explicit fifth-root example. Theorem~\ref{thm:threephases}
allows three independent rational phases, both signs of the base
and rational $N\ge9$.

\begin{introtheorem}\label{ac}
With the modular inputs of \eqref{eq:univ-param}, the seven lines
have the monomial coordinates in Theorem~\ref{thm:trinmonomials}.
Every transverse moment lies in the differential space of dimension
three generated by the cusp period over $\mathbb Q(x)$. The first
moment lies in the span of the period and its first derivative.
At the distinguished origins there are nineteen inverse branches,
eleven real for the positive Fourier parameters of
Corollary~\ref{cor:univtowers}.
\end{introtheorem}

Theorem~\ref{thm:rankthree} proves the differential assertions.
Theorem~\ref{thm:univcm} gives an explicit modular transfer and
Theorem~\ref{thm:wall-mot} gives the correction for a different
cycle. Counts precede identification of equivalent series. We use
the earlier modular identities as inputs and make no claim of
priority for numerical specializations.

\section{Proof strategy and dependencies}
A single line fixes the rational structure. The final projection at
Picard number twenty then works without a separate modular equation
for the other curves.
\begin{figure}[ht]
\centering
\begin{tikzpicture}
\node[ext] (sl) at (0,0) {Seven modular inputs\\\cite{SL}, \eqref{eq:univ-param}};
\node[base] (k) at (4.9,0) {Double covers\\Props.~\ref{prop:k3}, \ref{prop:six-lines}};
\node[ext] (g) at (9.8,0) {Six-line periods\\\cite{HLTY,HLY}};
\node[base] (r) at (0,-2) {Moment projection\\Thm.~\ref{thm:rankthree}};
\node[main] (c) at (4.9,-2) {Seven monomial rows\\Thm.~\ref{ac}, \ref{thm:trinmonomials}};
\node[base] (p) at (9.8,-2) {Logarithms and quadric\\Lem.~\ref{lem:trinelogs}, Prop.~\ref{prop:trinquad}};
\node[base] (u) at (0,-4) {Modular transfer\\Thm.~\ref{thm:univcm}};
\node[base] (q) at (4.9,-4) {Rational periods\\Thm.~\ref{thm:trinrational}};
\node[main] (a) at (9.8,-4) {Algebraic rays\\Thm.~\ref{aa}, \ref{thm:trinrays}};
\node[base] (w) at (0,-6) {Other cycles\\Thm.~\ref{thm:wall-mot}};
\node[base] (d) at (4.9,-6) {Divisor projection\\Thm.~\ref{thm:intrinsic}};
\node[main] (b) at (9.8,-6) {Nonzero CM series\\Thm.~\ref{ab}, \ref{thm:forallrays}};
\foreach \start/\finish in {sl/r,k/r,k/p,g/p,p/c,r/c,r/u,u/w,c/q,q/a,a/b,d/b}
\draw[arr] (\start)--(\finish);
\end{tikzpicture}
\caption{Dashed boxes denote prior inputs. Shaded boxes mark
the main results. The arrows record mathematical use.}
\end{figure}
The divisor projection uses comparison for first Chern classes
and the Lefschetz theorem on $(1,1)$ classes. Nonvanishing uses the
direction $v\partial_v$ of the original generating function. The
modular route supplies alternative constants when a Hauptmodul is
known. The two constructions require compatible choices of cycles
to describe the same series.
\section{The seven lines and their modular coordinates}\label{sec:setup}
The rational data and modular functions below are from \cite{SL}. We normalize all series at the cusp $x=0$ and keep the original order of rows. Write $T_n(b,c)=[t^n](t^2+bt+c)^n$.

Write $C_n=\Cen$ and $T(b,c)=T_n(b,c)$ in tables. Set $F=\sum a_n$, $J=\sum n a_n$, and $\theta=x\,d/dx$. The following parameterizations fix all normalizations. Here $B=(3-x)(9+x)$.
\begin{center}
\small\renewcommand{\arraystretch}{1.48}
\begin{tabular}{@{}lll@{}}\toprule
Line & $a_n$ & $R(x)$ \\ \midrule
VIII-6 & $T(1-x,1)T(B,9B)^2[x/(B(x+3)^4)]^n$ & $x^2/((x+9)(5x+9))$\\
VII-14a & $C_n T(1+x^2,x^2)^2[x/((1+x)^3(1-3x+4x^2))]^n$ & $-x(1+x)/(1-7x)$\\
VII-14b & $C_nT(1,u)^2z^n$ & $x^2$\\
VII-2a & $C_nT(2-x,2)^2[x/(4(1+x)(2+x)^2)]^n$ & $x^4/(4096(1+x)^2)$\\
VII-2b & $C_nT(1,u)^2z^n$ & $x^6/(1-12x^2)^2$\\
VII-34 & $C_nT(1,u)^2z^n$ & $x/(x+2)$\\
IX-6 & $C_nT(b_1,1)T(b_2,1)/(b_1+b_2)^{2n}$ & $x^3/(1+8x^3)^2$\\ \bottomrule
\end{tabular}
\end{center}
The three normalized pairs $(u,z)$ in order are
\begin{align*}
 &\left(\frac{x^2(2x-1)^2}{(x-1)^2(7x^2-2x-1)},
 \frac{-x(x-1)^2(7x^2-2x-1)}{(2x+1)(5x^2-1)^2}\right),\\
 &\left(\frac{(1-3x)^4}{3(1-4x)(1-6x)^2},
 \frac{3x(1-4x)(1-6x)^2}{(1+3x)^2(1-12x^2)}\right),\\
 &\left(\frac{4x(x+2)}{(x^2+2x+4)^2},\frac{x^2(x^2+2x+4)^2}{4(x-2)^2(x^2-2)^2}\right).
\end{align*}
With $P=x^2-x+1$, use
\[
 b_1=\frac{2x^5+12x^4-2x^3+5x^2+1}{xP^2},\qquad
 b_2=-\frac{2x^4-4x^3-6x^2+8x-1}{P^2}.
\]
At the cusp use $(xb_1,x^2)$ and base $1/(x(b_1+b_2)^2)$ in IX-6, by homogeneity. This bounded presentation is used for the period argument.

\subsection{Modular coordinates}
For $\eta_j=\eta(j\tau)$ use
\[
\begin{array}{ll}
 X_2=w/(1+64w)^2,& w=(\eta_2/\eta_1)^{24},\\
 X_6=1/(a+81/a+14),& a=(\eta_1\eta_2/(\eta_3\eta_6))^4,\\
 X_{14}=h/((1+h)(1+8h)),& h=(\eta_2\eta_{14}/(\eta_1\eta_7))^3,\\
 X_{34}=(f+17/f+2)/(k+16/k+5(f+17/f)+18),&
 f=\eta_1\eta_2/(\eta_{17}\eta_{34}),\\
 & k=(\eta_1\eta_{17}/(\eta_2\eta_{34}))^4 .
\end{array}
\]
The four polynomials $G_\ell(T)$ are
\begin{align*}
 G_2&=1-256T,& G_6&=(1+4T)(1-32T),\\
 G_{14}&=(1-4T)(1-18T+49T^2),&
 G_{34}&=(1-T)(1-T-4T^2)(1-9T+16T^2).
\end{align*}
In the same order the prefactors $\rho$ of \cite[Theorem A]{SL}
are given below, with all square roots positive at the origin.
\begin{align*}
 &\frac{(x+3)^2}{\sqrt{(x+9)(5x+9)}},\quad
 \frac{\sqrt{(1+x)^3(1-3x+4x^2)}}{1-7x},\quad
 (1-5x^2)\sqrt{\frac{1+2x}{1-2x}},\\
 &1+x/2,\quad \frac{1+3x}{1-3x},\quad
 \frac{\sqrt2(2-x)(2-x^2)}{(x+2)^{5/2}},\quad
 \frac{16x^4+4x^3-3x^2+x+1}{(1+8x^3)(x^2-x+1)}.
\end{align*}
The coefficients $\alpha,\beta$ of the first moment will be defined
intrinsically by projection.
\section{A common K3 surface for the three-factor series}\label{sec:trinomial-k3}

Write $T_n(b,c)=[t^n](t^2+bt+c)^n$. Introduce a variable $z$ independent of the six parameters and set
\[
 \mathcal F(z)=\sum_{n\geq0} z^n\prod_{i=1}^3 T_n(b_i,c_i),\qquad
 \mathcal J=z\,\partial_z\mathcal F.
\]
The binomial factor is $T_n(2,1)$. Type VII has a binomial and two equal factors, type VIII has two equal factors, and type IX has a binomial and two generally distinct factors. On a line, $F$ and $J$ are obtained by substitution \emph{after} differentiating. If every $b_i$ is nonzero, the independent coordinates up to rescaling are
\[
   u_i=c_i/b_i^2\quad (1\leq i\leq 3),\qquad v=z b_1 b_2 b_3.
\]
Indeed, $T_n(b_i,c_i)=b_i^nT_n(1,u_i)$. Thus the ambient problem has four parameters up to permutations. One can compare series under rescaling using $(v,\{u_1,u_2,u_3\})$, with the braces denoting a multiset.

\begin{proposition}\label{prop:k3}
Work over $\mathbb C$. Permute the factors to place the binomial factor last when present. Suppose $z c_1c_2c_3\ne0$, $b_i^2\ne4c_i$ for $i=1,2$, and
\begin{equation}\label{eq:k3-open}
 z\prod_{i=1}^3(b_i+2\epsilon_i\sqrt{c_i})\ne1
 \qquad(\epsilon_i=\pm1).
\end{equation}
With $P_i=t_i^2+b_i t_i+c_i$, $Q_i=t_i$, $U=Q_1 Q_2$, $V=P_1 P_2$ and $\gamma_\pm=b_3\pm2\sqrt{c_3}$, a smooth projective model of
\begin{equation}\label{eq:k3-double}
 w^2=(U-z\gamma_+ V)(U-z\gamma_- V)
\end{equation}
is a K3 surface $S$. For $z$ sufficiently small and nonzero,
\begin{equation}\label{eq:k3-period}
 \mathcal F(z)=\frac{1}{(2\pi i)^2}\int_{\Gamma_z}\omega,
 \qquad \omega=\frac{dt_1\wedge dt_2}{w},
\end{equation}
where $\omega$ extends to a nowhere vanishing holomorphic two-form and $\Gamma_z$ is the lift of the oriented torus $|t_1|=|t_2|=1$ on which $w/U\to1$ as $z\to0$.
For each of the seven lines this gives a smooth projective family on a nonempty Zariski open of the parameter curve, a relative algebraic two-form and a locally constant integral homology class near the punctured origin. No extraction of square roots on the base is required.
\end{proposition}

\begin{proof}
Homogenize each $P_i,Q_i$ to degree two on its projective line, so $Q_i$ has distinct roots $0,\infty$. The pairs are coprime, and $P_1,P_2$ have distinct roots. In $\mathbb P^1\times\mathbb P^1$ the pencil $U-\lambda V$ of bidegree $(2,2)$ has eight simple base points, four on $Q_1=P_2=0$ and four on $Q_2=P_1=0$. At each of them $U,V$ are local parameters up to local trivialization. The two members in \eqref{eq:k3-double} meet transversally there and nowhere else. For $\lambda\ne0,\infty$ the member away from the base points is given by
\[
 (t_1+b_1+c_1/t_1)(t_2+b_2+c_2/t_2)=1/\lambda .
\]
Its singular points require $t_i=\pm\sqrt{c_i}$ for both $i$, which \eqref{eq:k3-open} excludes for the branch members. A member with $\gamma_\pm=0$ consists of the four lines $U=0$ with four transverse intersections distinct from the base points. These exhaust the additional nodes.

Blow up all the nodes on the base quadric and denote the result by $Y$, with exceptional curves $E_j$. The strict transform of the branch divisor is smooth and is twice the class
\[
 L=(2,2)-\sum_j E_j=-K_Y,
\]
where bidegrees denote pullbacks. The double cover $f:S\to Y$ branched there is smooth and connected. The double cover formulas give $K_S=f^*(K_Y+L)=0$ and $f_*\mathcal O_S=\mathcal O_Y\oplus\mathcal O_Y(-L)$. Thus $H^1(S,\mathcal O_S)=0$ by rationality of $Y$ and Serre duality. The form in \eqref{eq:k3-period} is the canonical generator from $K_Y+L=0$. In local coordinates at a node, blowing up $(s,t)=(s,sv)$ cancels the common factor $s$ in $ds\wedge dt$ and $w$. At a smooth branch point the cover coordinate is a local square root and cancels the simple ramification factor in the numerator. This also verifies extension across the resolution.

Write $A_i=t_i+b_i+c_i/t_i$. For small $|z|$ the geometric expansion of $(1-z A_1 A_2 A_3)^{-1}$ converges uniformly on the unit three-torus. Its constant term in all variables is $\mathcal F(z)$. Taking the constant term in $t_3$ first gives
\[
 \left((1-b_3 z A_1 A_2)^2-4c_3 z^2 A_1^2 A_2^2\right)^{-1/2}=U/w,
\]
by the central binomial expansion with constant term one. The remaining two Cauchy integrals give \eqref{eq:k3-period}. Differentiating the period with $b_i,c_i$ fixed pairs $\Gamma_z$ with the Gauss--Manin derivative $\nabla_{z\partial_z}[\omega]$.

For the seven parametrizations all $b_i,c_i$ in the regular presentation are bounded near $x=0$ and $z=r(x)\to0$. The first two discriminants are nonzero at the origin, and $zc_1c_2c_3$ is a nonzero rational function. Thus the hypotheses hold on a small punctured neighbourhood. The unit torus therefore lifts continuously there. On the parameter curve discard the poles, the exceptional points in the hypotheses, and the isolated zeros of $b_3^2-4c_3$ if this function is not identically zero. The nodes just described form a finite \'etale scheme over the remaining base. Blowing up that scheme and taking the double cover works relatively. Its branch equation is $U^2-2zb_3UV+z^2(b_3^2-4c_3)V^2$, which is defined before choosing the two roots.
\end{proof}

\paragraph{Independence of the projection.}
The dense torus equation $z A_1A_2A_3=1$ is symmetric in the factors.
Solving for $t_3$ gives a quadratic with discriminant
$(1-z\gamma_+ A_1 A_2)(1-z\gamma_- A_1 A_2)$. Thus the smooth K3
models obtained by different permissible projections are birational,
hence isomorphic. This justifies reordering equal factors when counting
divisors.

\paragraph{Divisors visible in the pencil.}
The construction is an instance of quadratic base change on a rational elliptic surface. Compare \cite{GS}. The eight base point blowups resolve the pencil to a morphism with genus-one general fibre by adjunction, and each exceptional curve is a section. Dividing \eqref{eq:k3-double} by $V^2$ exhibits the quadratic extension of the base $U/V$. There is an elementary lower bound on the geometric Picard number,
\[
 \operatorname{rank}\operatorname{NS}(S)\ \geq\ 
 16+\mathbf{1}_{b_3^2=4c_3}
   +\mathbf{1}_{(b_1,c_1)=(b_2,c_2)} .
\]
In particular the bounds are $18$ for VII and $17$ for VIII and IX, placing the equal factors first in VIII.

Indeed the pullback of $\operatorname{NS}(Y)$ gives rank $10$ or $14$ according as the grid $U=0$ is unbranched or branched. Each unbranched grid ($V=0$, and also $U=0$ when available) is a cycle of four rational curves disjoint from the branch after resolution. It lifts to two copies, since the double cover is pulled back from the base of the pencil near that fibre. The differences of corresponding components from the two copies are anti-invariant and orthogonal to the pullback. Deleting one component, their intersection matrix is twice the negative Cartan matrix of type $A_3$, giving three more independent classes per unbranched grid. In the equal-factor case put $(b_i,c_i)=(b,c)$ for $i=1,2$ and take $a+a'=b$, $aa'=c$. Then
\[
 V-(b^2-4c)U=\prod_{d\in\{a,a'\}}
      (t_1t_2+d(t_1+t_2)+c).
\]
Both factors are smooth $(1,1)$ curves since $c-d^2\ne0$, and meet transversally at $t_1=-t_2=\pm\sqrt c$. This is a further unbranched fibre by \eqref{eq:k3-open}. The difference between the two lifts of one component has square $-4$ and is orthogonal to all previous classes. Adding the ranks proves the bound.

\subsection{The six-line double plane and the dimensions of the families}
The four parameters have a classical geometric interpretation. For the period map of double planes branched in six lines, see K.~Matsumoto, T.~Sasaki and M.~Yoshida, \emph{The monodromy of the period map of a 4-parameter family of K3 surfaces and the hypergeometric function of type $(3,6)$}, Int. J. Math. \textbf{3} (1992), 1--164. We give the map from the trinomial coordinates, including the binomial degeneration.

\begin{proposition}\label{prop:six-lines}
The surface $S$ of Proposition~\ref{prop:k3} admits a rational map of degree four to the minimal resolution $S'$ of the double plane
\begin{equation}\label{eq:six-lines}
 W^2=\big((\xi-b_1)^2-4c_1\big)
       \big((1-b_2\eta)^2-4c_2\eta^2\big)
       (\eta-z\gamma_+\xi)(\eta-z\gamma_-\xi).
\end{equation}
The map pulls $d\xi\wedge d\eta/W$ back to $\omega$. The two K3 surfaces have the same Picard number. The very general Picard numbers in the indicated parameter spaces are
\[
\begin{array}{c|l|c|c}
 &\text{conditions on the normalized parameters}&\dim &\operatorname{rank}\operatorname{NS}\\ \hline
 \text{ambient}&\text{none}&4&16\\
 \mathrm{VIII}&u_1=u_2&3&17\\
 \mathrm{IX}&u_3=1/4&3&17\\
 \mathrm{VII}&u_1=u_2,\quad u_3=1/4&2&18 .
\end{array}
\]
These parameter spaces are larger than the individual one-parameter lines.
\end{proposition}

\begin{proof}
Put $\delta_i=t_i-c_i/t_i$ and set
\[
 \xi=A_1,\qquad \eta=A_2^{-1},\qquad
 W=-\delta_1\delta_2\eta^2 w/U .
\]
The equation and the pullback follow from $dA_i=\delta_i\,dt_i/t_i$. Given $\xi,\eta$, each $t_i$ has two choices, and $W$ then determines $w$ generically. The two commuting involutions replacing $t_i$ by $c_i/t_i$ and $w$ by $-c_iw/t_i^2$ fix $\xi,\eta,W$ and preserve the two-form. They give the quotient of degree four. They act regularly on $S$ since a birational self-map of a smooth K3 surface is regular.

In the projective plane the branch lines comprise two vertical lines, two horizontal lines and two lines through the origin. The only possible triple point is the horizontal point at infinity when one $\gamma_\pm$ vanishes. Indeed a triple intersection in the affine plane is excluded by \eqref{eq:k3-open}. Ordinary double points of the arrangement give $A_1$ singularities of the cover, and an ordinary triple point gives a $D_4$ singularity, locally $w_0^2=st(s-t)$. Thus $S'$ is K3 by the double cover formula with $L=\mathcal O_{\mathbb P^2}(3)$ and crepant resolution of rational double points.

Resolve the rational map by blowing up $S$. On the resolution the pullback from $S'$ is injective in rational cohomology by the degree formula. It sends the orthogonal complement of $\operatorname{NS}(S')$ into that of the resolved source, by the projection formula. The latter is the transcendental part of $S$, since blowups add divisor classes. The image of the transcendental subspace contains the holomorphic and antiholomorphic lines after complexification. Its orthogonal complement in the transcendental part is therefore rational of type $(1,1)$ and hence zero by the Lefschetz theorem on $(1,1)$ classes. This proves equality of Picard numbers.

For the dimension assertion take $b_i\ne0$ and normalize all three to one. Label the three pairs of lines. The intersection points within the pairs are three noncollinear points, which we put at the two indicated points at infinity and the origin. The remaining projectivities scale $\xi,\eta$ separately. Let $r_\pm$ be the two vertical coordinates, $s_\pm$ the reciprocals of the horizontal coordinates, and $p_\pm$ the two slopes. Taking $a=r,s,p$ for $i=1,2,3$ respectively gives
\[
 u_i=\frac{(a_+-a_-)^2}{4(a_++a_-)^2}
 ,\qquad
 v=\frac{(r_++r_-)(s_++s_-)(p_++p_-)}8.
\]
These quantities are independent of the two scalings and recover the parameters. Conversely, on the open where the three sums are nonzero, the two scalings can make the first two sums equal to two. The formulas then recover the six lines. Thus the ambient family reaches a dense open of the classical configuration space. Forgetting the labels introduces only finitely many choices, including when a slope is zero.

For completeness, a fixed $S$ occurs for at most countably many normalized tuples. Its automorphism group is countable, since the stabilizer of an ample class is a linear algebraic group with zero Lie algebra and the Picard group is countable. Thus there are only countably many choices of the two involutions, each determining $S'$ up to isomorphism by minimality. On $S'$ the morphism to the plane is the complete linear system of the pullback of a line. Indeed the direct image of the structure sheaf is $\mathcal O\oplus\mathcal O(-3)$ by normality of the double plane and the double cover construction, so this pullback has three independent sections. There are countably many such line bundles. The reconstruction of the parameters proves the assertion.

On a dense open of each $d$-dimensional locus in the table, the resolution in Proposition~\ref{prop:k3} works relatively where the branch singularities retain their type. The local period map has image of dimension $d$. Otherwise at a point of maximal differential rank it would have positive-dimensional local fibres, giving isomorphic surfaces by local Torelli for K3 surfaces \cite[Chapter~6, Theorem~2.8]{Huy}. This contradicts countability. In a marked period domain, Picard number at least $r$ imposes membership in a countable union of loci of dimension at most $20-r$, by orthogonality to $r$ independent integral classes spanning a lattice of signature $(1,r-1)$. Hence the very general Picard number is at most $20-d$. The visible divisors above give equality.
\end{proof}

\paragraph{The discriminant at the VIII-6 contact.}
For $B=(3-x)(9+x)$ and $0<x<1$, take the three pairs $(1-x,1),(B,9B),(B,9B)$ and $z=x/(B(3+x)^4)$. The largest absolute critical product in \eqref{eq:k3-open} is
\[
 h_+(x)=\frac{x(3-x)(\sqrt B+6)^2}{(3+x)^4}.
\]
Writing $h_-$ for the same expression with $-6$ in place of $+6$, direct expansion gives
\[
 (1-h_+)(1-h_-)=\frac{9(5x-3)^2}{(x+3)^4}.
\]
At $x=3/5$ exactly one signed product is one. The Hessian of $A_1 A_2$ at the corresponding critical point is diagonal with two nonzero entries. The moving branch curve acquires a node and the double cover acquires one extra ordinary double point. Since $1-h_-$ is nonzero there, the line meets the critical divisor to order two. This local calculation explains the contact order. Determining which real period the series selects after contact requires a separate comparison of cycles.
\section{A rank-three variation and all transversal moments}\label{sec:allmoments}

Our input from \emph{Seven Lines} is its Theorem~A and its Hauptmodul and
Schwarzian propositions. In this section we do not use its Theorem~B.
Write $R(x)$ for the rational pullback denoted there by $X(x)$ and put
$X=X_\ell$, $G=G_\ell$, $\theta=x\,d/dx$. Thus, as germs at the cusp,
\begin{equation}\label{eq:univ-param}
 F=\sum_{n\ge0}a_n(x)=\rho(x)Z_\ell(R(x)),\quad
 R(x)=X(\tau),\quad
 Z_\ell(X(\tau))=\frac{X'(\tau)}{2\pi i X(\tau)\sqrt{G(X(\tau))}} .
\end{equation}
Here $R,\rho^2\in\mathbb Q(x)$, $G\in\mathbb Q[T]$, $R(0)=0$,
$\rho(0)=G(0)=1$. The square root starts at $1$. The coordinate $X$ is
a Hauptmodul of $\Gamma=\Gamma_0(\ell)^+$ with $X=q+O(q^2)$ in
$\mathbb Q[[q]]$, $q=\exp(2\pi i\tau)$. Each group in question has a
single cusp. Its elements admit rational matrices of positive determinant
up to scalar. Its subgroup $\Gamma_0(\ell)$ has finite index.

Work on the common regular open of the parameter curve. Specifically, take
the smooth projective family of Proposition~\ref{prop:k3} and exclude zeros
and poles of $\rho^2$, $R$, $G(R)$ and $R'$, and preimages of elliptic
values of $X$. A lift $\tau$ is chosen locally by continuation.
The CM condition on $\tau$ is independent of this choice, since the
changes of lift are rational fractional linear transformations.

\begin{theorem}\label{thm:rankthree}
On each of the seven lines the geometric Picard number of the complex
K3 fibre is $19$ if $\tau$ is not imaginary quadratic and $20$ otherwise.
After a finite cover the moving rank-three summand of rational
cohomology has the symmetric-square monodromy of the modular parameter.
In a rational basis its periods are proportional to $(1,\tau,\tau^2)$.

For every $k\ge0$ the moments $M_k=\sum_{n\ge0}n^k a_n(x)$, with
$M_0=F$, satisfy
\begin{equation}\label{eq:univ-mom}
 M_k\in\mathbb Q(x)F+\mathbb Q(x)\theta F+
                 \mathbb Q(x)\theta^2 F,\qquad
 M_1\in\mathbb Q(x)F+\mathbb Q(x)\theta F .
\end{equation}
The three displayed generators form a basis of the differential
$\mathbb Q(x)$-space generated by all moments. The conclusions apply
also to other rational specializations of Proposition~\ref{prop:k3}
satisfying \eqref{eq:univ-param} with the same modular hypotheses,
bounded $b_i,c_i$ at zero, $z\to0$ and nonconstant $R$.
\end{theorem}

\begin{proof}
\emph{The orbit of a period.}
Pass to a connected finite cover on which $\rho$ and $\sqrt{G(R)}$
are single valued. The monodromy on $\tau$ has finite index in $\Gamma$.
Indeed one can delete finitely many additional values and all their
preimages so the map to the punctured $X$-line is a finite unramified
cover. Analytic continuation of the inverse Hauptmodul on that punctured
line gives all of $\Gamma$, since the upper half-plane with the preimages
of the deleted points removed is connected. Taking the cover restricts
to finite index. Restoring regular points cannot shrink the image.

For $g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$
in this image, differentiation of $X(g\tau)=X(\tau)$ gives
\[
 F\ \longmapsto\ \frac{(c\tau+d)^2}{\det g}F .
\]
Thus the rational span of its continuations is
$W=\langle F,\tau F,\tau^2 F\rangle_{\mathbb Q}$.
Indeed the group contains powers of both integral upper and lower
unipotents, and three distinct lower unipotents suffice to span these
three functions. They are independent even over the complex constants.
The action on quadratic polynomials is the symmetric square divided by
the determinant, up to passage to the dual, which is isomorphic by the
discriminant pairing. Restricting further to the preimage of
$\Gamma_0(\ell)$ removes the determinant. This representation is
absolutely irreducible since the two unipotent subgroups generate a
Zariski dense subgroup of $\mathrm{SL}_2$.

\emph{Why a single period suffices here.}
Let $H=H^2(S_x,\mathbb Q)$ with its monodromy action, using Poincar\'e
duality for cycles. The period map from the orbit span of the lifted
torus in \eqref{eq:k3-period} onto $W$ is equivariant, taking periods as
germs with the common factor $(2\pi i)^{-2}$. We use Deligne \cite[(4.2.5), (4.2.6), (4.2.8)(i)--(ii)]{Del}. For this smooth projective family over
a smooth algebraic curve, monodromy is semisimple and the endomorphism
algebra commuting with monodromy is stable under conjugation by the
Hodge circle at every point. Thus $W$ occurs as a subrepresentation
on which the period map is an isomorphism onto $W$.

Let $I$ be its full rational isotypic component. It is orthogonal to
the other components for cup product by self-duality and Schur's lemma.
The real Hodge circle fixes the primitive central idempotents of the
real commutant, since it is connected and their set is finite.
Consequently $I$ is a Hodge substructure. The periods just obtained are
nonzero at each point, so $I$ contains $H^{2,0}$ and $H^{0,2}$.
We check that there is exactly one copy of $W$. Write
$I_{\mathbb R}=W_{\mathbb R}\otimes M$. By absolute irreducibility its
commutant is $1\otimes\operatorname{End}_{\mathbb R}(M)$. The infinitesimal
generator $D$ of the Hodge circle on $I_{\mathbb R}$ therefore has the form
\[
 D=A\otimes1+1\otimes B,\qquad \operatorname{tr}B=0.
\]
Indeed the induced derivation $\delta$ of the matrix algebra is inner. In matrix units take $B=\sum_j\delta(E_{j1})E_{1j}$, for which
$[B,E_{kl}]=\delta(E_{kl})$, and subtract a scalar for the trace.
The remaining operator commutes with the full matrix algebra.
The operator $D$ is semisimple, with eigenvalues among $0,2i,-2i$
and each nonzero one occurring once. Hence $A,B$ are semisimple
(their commuting nilpotent parts must sum to zero and so are scalar,
hence zero). Both have trace zero and purely imaginary eigenvalues,
by taking sums of their eigenvalues. As $A$ is real of size three,
it is either zero or has spectrum $0,a,-a$ with $a\ne0$.
The first possibility would make the extreme multiplicities multiples
of three. For any eigenvalue $b$ of $B$ the three numbers
$b,b+a,b-a$ must therefore be $0,2i,-2i$ in some order. Thus $b=0$
and the extreme multiplicities imply $\dim M=1$.

It follows that $I^\perp$ has rank $19$ and type $(1,1)$.
By the Lefschetz theorem on $(1,1)$ classes these are divisor classes
over $\mathbb Q$. In $I$ the rational classes of type $(1,1)$ are the
kernel of pairing with $\omega$, as rational classes are real.
This kernel is exactly the space of rational relations among
$1,\tau,\tau^2$. Its dimension is one at CM and zero elsewhere.

\emph{The torus has no component in the persistent divisor space.}
Denote its Poincar\'e dual by $s=s_I+s_\perp$ for the preceding
orthogonal splitting. The fibrewise torus has self-intersection zero because a small radial displacement on the base lifts to a disjoint isotopic
torus. It is orthogonal to a monodromy-invariant ample class $H_0$.
In fact on the blown-up quadric its projection misses all exceptional
curves and pairs trivially with both rulings, since the projections to
the two projective lines factor through circles. Take the pullback by
the finite double cover of a relatively ample divisor on that quadric.
This $H_0$ belongs to $I^\perp$ by irreducibility of $I$.

A loop around the punctured origin fixes $s$ by the torus construction.
On $I$ a suitable power is a nonidentity unipotent of symmetric-square
type, since $X=q+O(q^2)$ and $R$ has strictly positive order at zero.
Its fixed line is isotropic because it lies in the image of the unipotent
minus the identity by the single Jordan block of size three, and this
image is orthogonal to the fixed line. Hence $s_I^2=0$, so also
$s_\perp^2=0$. The Hodge index theorem gives negative definiteness on
$I^\perp_{\mathbb R}\cap H_0^\perp$. This proves $s_\perp=0$.
This step matters for derivatives transverse to the parameter curve.

\emph{Projection of derivatives.}
Use the Gauss--Manin connection $\nabla$ and set
$\omega_j=\nabla_\theta^j\omega$ along the line. Since the flat summand
$I$ contains $\omega$, it contains all $\omega_j$. The first three
are independent since their period matrix has determinant, up to a nonzero
constant, $2F^3(\theta\tau)^3$ by the Wronskian of $1,\tau,\tau^2$.
They are thus a frame of $I_{\mathbb C}$ on the regular open.
For the ambient family differentiate at fixed $b_i,c_i$ and restrict
only afterwards. Put
\[
 \eta_k=\left.(\nabla_{z\partial_z})^k\omega\right|_{\rm line},\quad
 P_{ij}=(\omega_i,\omega_j),\quad
 v_{k,i}=(\omega_i,\eta_k)\qquad(0\le i,j\le2),
\]
using the algebraic de Rham cup product and trace. This differentiation
is defined in the same relative construction as in
Proposition~\ref{prop:k3}, varying $z$ near the line. All entries of
$P,v_k$ are rational functions over $\mathbb Q$ by algebraic de Rham
cohomology and the algebraic Gauss--Manin connection
\cite{KO}. Cup product is nondegenerate on $I$,
so $P^{-1}v_k$ gives the coefficients of the orthogonal projection to $I$.
Since $s\in I$, pairing and termwise differentiation near zero give
\[
 M_k=\sum_{j=0}^2(P^{-1}v_k)_j\,\theta^j F.
\]
For $k=1$, $(\omega,\eta_1)=0$ by differentiating
$(\omega,\omega)=0$. The kernel of pairing with $\omega$ on $I_{\mathbb C}$
has basis $\omega_0,\omega_1$, since likewise $(\omega,\omega_1)=0$.
The last coefficient therefore vanishes.
The same Gram calculation for $\omega_3$ proves differential closure.
An order at most two scalar operator over $\mathbb Q(x)$ annihilating
$F$ would annihilate all its continuations, contradicting their nonzero
Wronskian. This proves minimality and uniqueness.
\end{proof}

In particular the rational functions $\alpha,\beta$ of Theorem~B of
\emph{Seven Lines} must be the first two entries of $P^{-1}v_1$.
This argument gives their existence independently of the verification
of their tabulated expressions. The conclusion concerns a rational
variation and its periods. It does not identify an integral lattice or
exhibit an algebraic correspondence with a specific elliptic product.
For the broader relation of rank-$19$ K3 families to modular
uniformization see \cite{Dor}.

\section{CM transfer without a prescribed list of discriminants}
\label{sec:univ-cm}
We give a local version of the modular-equation method of \cite{CCL}.
See also \cite[Theorem~2.4]{CCY} and the fixed-point calculation in
\cite{SL}. Other constructions include \cite[Theorem~1.1]{Bab} and
the families of Sato triples in \cite{HPR}.
We allow the plane equation of the correspondence to be singular
and keep track of the analytic branch. Set
\[
 h=\frac{\theta R}{R},\qquad d=\frac{\theta\rho}{\rho},
 \qquad M_1=\alpha F+\beta\theta F .
\]

\begin{theorem}\label{thm:univcm}
Let $\tau_0=u+iv$ be imaginary quadratic, $v>0$.
Let $T=X(\tau_0)=R(x_0)$ be finite and nonzero with
$X'(\tau_0)G(T)\ne0$. Suppose all the displayed pullback data are
regular at $x_0$, with $\rho\beta h\ne0$. Use compatible continuations
of \eqref{eq:univ-param} from the cusp, with the inverse of $X$ taking
$T$ to $\tau_0$. Define
\[
 \gamma t=u-\frac{v^2}{t-u},\qquad
 \sigma=X\circ\gamma\circ X^{-1},\qquad
 \kappa_2=\tfrac12\sigma''(T),\quad
 \lambda=1+\frac{TG'(T)}{2G(T)}-T\kappa_2 .
\]
Then $T,x_0,\kappa_2,\lambda$ are algebraic and
\begin{equation}\label{eq:univcm}
 (M_1+AF)(x_0)=\frac C\pi,\qquad
 A=(\beta h\lambda-\alpha-\beta d)(x_0),\qquad
 C=\frac{(\rho\beta h)(x_0)}{2v\sqrt{G(T)}} .
\end{equation}
Here $A,C$ are algebraic with $C\ne0$. This gives
$\sum_{n\ge0}(n+A)a_n(x_0)=C/\pi$ whenever the convergent series
represent the chosen germs. A sufficient condition is continuation
along a path inside an open set of normal convergence from the cusp.
\end{theorem}

\begin{proof}
Since $u,v^2\in\mathbb Q$, $\gamma$ is represented by a rational
matrix of positive determinant. The groups $\Gamma$ and
$\gamma^{-1}\Gamma\gamma$ are commensurable. Indeed after clearing
denominators of a matrix representative and its inverse, a sufficiently
deep principal congruence subgroup belongs to both groups, and the
same argument applies in reverse. The two functions $X$ and
$X\circ\gamma$ are meromorphic on the compactified common cover, hence
algebraically dependent. Their expansions at infinity have algebraic
Puiseux coefficients. By the single cusp property we may multiply
$\gamma$ on the left by an element of $\Gamma$ to make it upper
triangular, replacing $q$ by a root of unity times a positive rational
power of $q$. A linear dependence over $\mathbb C$ among finitely many
monomials descends to $\overline{\mathbb Q}$ by taking a finite basis
of the rows of the coefficient matrix. Take an irreducible equation
$\Phi(X,X\circ\gamma)=0$ over $\overline{\mathbb Q}$.

Now $\sigma(T)=T$, $\sigma'(T)=-1$, so the diagonal is not this
irreducible correspondence and $\Phi(t,t)$ is a nonzero polynomial
vanishing at $T$. The value $x_0$ is algebraic by the rational map $R$.
In $\Phi(T+w,T-w+w^2Y)$ divide by the largest common power of $w$
and set $w=0$. This gives a nonzero polynomial in $Y$ which vanishes
at $\kappa_2$, even when both partial derivatives of $\Phi$ vanish.
Selecting its correct root still requires the specified local branch.

Differentiating $X\circ\gamma=\sigma\circ X$ twice and using
$\gamma''(\tau_0)=-2i/v$ gives
\[
 \frac{X''(\tau_0)}{X'(\tau_0)}-\kappa_2X'(\tau_0)=\frac{i}{v}.
\]
Differentiate \eqref{eq:univ-param} with $\theta_T=T\,d/dT$ to obtain
\[
 2\pi i\sqrt{G(T)}\,(\theta_T+\lambda)Z_\ell(T)
 =\frac{X''(\tau_0)}{X'(\tau_0)}
   +\frac{X'(\tau_0)}{T}
       \left(\lambda-1-\frac{TG'(T)}{2G(T)}\right)
 =\frac{i}{v}.
\]
The chain rule gives
$M_1=(\alpha+\beta d)F+\rho\beta h\,(\theta_T Z_\ell)(R)$,
which proves \eqref{eq:univcm}. The regularity conditions and
$\rho^2\in\mathbb Q(x)$ give all assertions about the constants.
\end{proof}

\begin{corollary}\label{cor:univtowers}
For all sufficiently large positive integers $N$ set
$\tau_0=i\sqrt{N/\ell}$ separately at each level. The seven lines then
give $19$ inverse branches approaching the cusp, $11$ of them real.
All give convergent series in \eqref{eq:univcm}. These counts are for
branches, before identifying equivalent summands.
For any regular CM specialization with order discriminant $\Delta$,
write $H(\Delta)$ for the proper ideal class number of that order.
If $a_1(x_0)$ is finite then
\begin{equation}\label{eq:univdegree}
 H(\Delta)\le 2^{\nu(\ell)}\,\deg(a_1)\,
 [\mathbb Q(a_1(x_0)):\mathbb Q],
\end{equation}
where $\nu(\ell)$ counts distinct prime divisors and $\deg$ is the
degree as a rational map. In particular each line gives infinitely
many distinct normalized summand sequences, even restricting to real
parameters. Their coefficient fields have unbounded degree.
\end{corollary}

\begin{proof}
Write $R(x)=r_e x^e+O(x^{e+1})$. The next table follows from the rational
pullbacks and $a_1=z b_1b_2b_3$.
\[
\begin{array}{c|r|r|r|r}
 \text{line}& e&r_e&\text{real branches}&\deg(a_1)\\\hline
 \mathrm{VIII}\text{-}6&2&1/81&2&4\\
 \mathrm{VII}\text{-}14\mathrm a&1&-1&1&5\\
 \mathrm{VII}\text{-}14\mathrm b&2&1&2&5\\
 \mathrm{VII}\text{-}2\mathrm a&4&1/4096&2&3\\
 \mathrm{VII}\text{-}2\mathrm b&6&1&2&4\\
 \mathrm{VII}\text{-}34&1&1/2&1&6\\
 \mathrm{IX}\text{-}6&3&1&1&10
\end{array}
\]
As $T=X(\tau_0)\sim \exp(-2\pi\sqrt{N/\ell})>0$, the $e$ local
solutions are asymptotic to the $e$ roots of $T/r_e$.
They are regular for large $N$, with $h\to e$. Moreover
$\beta$ cannot vanish identically for these lines, as seen, for example,
from the rational expressions in \emph{Seven Lines}, Theorem~B.
For the bounded presentations at the cusp,
\[
 |a_n(x)|\le
 \left(|z(x)|\prod_{j=1}^3
 (|b_j(x)|+2\sqrt{|c_j(x)|})\right)^n
\]
by the multinomial theorem. The base tends to zero, proving normal
convergence with any fixed polynomial weight in $n$ on a sufficiently
small disc. This also fixes all signs and branches from the cusp.

For squarefree $\ell$ the Atkin--Lehner cosets of $\Gamma_0(\ell)$
in $\Gamma$ are indexed by $m\mid\ell$. For each such $m$ a representative
$\left(\begin{smallmatrix}ma&b\\\ell c&md\end{smallmatrix}\right)$
of determinant $m$ factors as an integral determinant-one matrix
times $\operatorname{diag}(m,1)$. Thus the monic polynomial
$\prod_{m\mid\ell}(Y-j(m\tau))$ has $\Gamma$-invariant coefficients.
They belong to $\mathbb Q(X)$ since they are rational in the Hauptmodul
with rational Fourier expansions (apply the same finite-rank descent
to numerator and denominator). They have no poles at finite noncuspidal
values. Hence $j(\tau_0)$ has degree at most $2^{\nu(\ell)}$ over
$\mathbb Q(x_0)$. The main theorem of complex multiplication gives
$[\mathbb Q(j(\tau_0)):\mathbb Q]=H(\Delta)$, and $x_0$ has degree
at most $\deg(a_1)$ over $\mathbb Q(a_1(x_0))$.
This proves \eqref{eq:univdegree}. Finally take $N=\ell p^2$ for odd
primes $p$. The order at $\tau_0=ip$ has discriminant $-4p^2$, and the
order class number formula gives
$H(-4p^2)=(p-(\frac{-4}{p}))/2$. For these two classical results see
\cite[Theorems 11.1 and 7.24]{Cox}. Thus the degrees of the first coefficients
already tend to infinity along this subsequence.
\end{proof}

The class-number bound is a necessary test for low-degree searches.
For example, rational $a_1$ forces $H(\Delta)\le6$ on VII-2a
and $H(\Delta)\le40$ on IX-6. It gives no sufficiency criterion for
rationality. Likewise the transfer at a regular CM point does not
identify a period after a path has crossed a singular fibre.
\section{The four mirror coordinates and the seven modular curves}
\label{sec:mirror-trinomials}

We give an explicit change of variables between trinomial series and the
six-line hypergeometric system $E(3,6)$. The main point is that the
logarithmic periods can be computed one trinomial factor at a time.
This gives a test for Picard rank, an exact table for the seven curves,
and further algebraic families. All statements about period bases below
are over $\mathbb Q$ or $\mathbb C$ as indicated. We make no assertion
about saturation of an integral lattice.

We abbreviate \cite{HLTY} and \cite{HLY} by HLTY and HLY, respectively. The GKZ system, its distinguished series
and the two resolutions of the moduli space are due to these authors.
We use the chart at $o_1$ of HLY.

\subsection{A cyclic presentation and its change of variables}

Write $p_n(u)=T_n(1,u)$ and
$\mathcal F=\sum_{n\ge0}v^n\prod_i p_n(u_i)$.
Unless otherwise indicated $1\le i\le3$, with indices read cyclically.
Take $d_1d_2d_3=v$, put $A_i=d_i(1+2\sqrt{u_i})$,
$B_i=d_i(1-2\sqrt{u_i})$, and set
\[
 r_i=B_i/A_i,\qquad P=\prod_i A_i,\qquad
 Z_i=\frac{r_i-1}{1-Pr_i},\qquad Z_4=P.
\]
The three pairs of branch lines in \eqref{eq:six-lines} become
$X_i-A_iX_{i+1},X_i-B_iX_{i+1}$ in homogeneous coordinates
$(X_1,X_2,X_3)=(\xi,h,\eta)$, initially with
$(d_1,d_2,d_3)=(b_1,b_2,zb_3)$. A diagonal projectivity redistributes
the $d_i$ while preserving $v$.

\begin{proposition}\label{prop:trinomial-GKZ}
On the cover ordering the two lines of each pair the change of variables
is birational. Its projection to the original coordinates is
\begin{equation}\label{eq:gkz-inverse}
 u_i=\frac{Z_i^2(1-P)^2}{4(2+(1+P)Z_i)^2},\qquad
 v=\frac{P\prod_i(2+(1+P)Z_i)}{8\prod_i(1+PZ_i)}.
\end{equation}
With $1/k!=0$ for integers $k<0$ we have the identity of germs
\begin{align}
 \Omega(Z)&=\sum_{m_1,m_2,m_3,n\ge0}
 \frac{\prod_i(1/2)_{m_i}\,Z_i^{m_i}}
 {\prod_i(n-m_i)!\prod_{i<j}(m_i+m_j-n)!}\,P^n,
  \label{eq:trinomega}\\
 \mathcal F&=\frac{\sqrt{\prod_i(1+PZ_i)}}{1-P}\,\Omega(Z).
 \label{eq:trinGKZ}
\end{align}
The square root starts at one. The identity holds for bounded $Z_i$ and
sufficiently small $|P|$ wherever the indicated parameters are defined.
In particular the binomial face is $Z_3=-1$ for the ordering $B_3=0$.
\end{proposition}

\begin{proof}
Inversion uses $r_i=(1+Z_i)/(1+PZ_i)$. Balance the $d_i$ so each is
$O(|v|^{1/3})$ near the cusp. The constant term in the two torus variables
$X_1/X_3,X_2/X_3$ of
\[
 \prod_i [(1-A_i X_{i+1}/X_i)(1-B_i X_{i+1}/X_i)]^{-1/2}
\]
is $\mathcal F$. Indeed the exponents selected from the three generating
functions for $p_n$ must agree. In the corresponding two-form make the
projective substitution $Y_i=X_i-A_iX_{i+1}$. Its linear determinant
is $1-P$. Direct inversion gives
\[
 X_i-B_iX_{i+1}=\frac{1-Pr_i}{1-P}
 (Y_i-A_i Z_iY_{i+1}-A_i A_{i+1} Z_iY_{i+2}).
\]
The projective area form transforms by the inverse determinant.
Factoring out the three diagonal coefficients therefore gives the
prefactor in \eqref{eq:trinGKZ}. The image torus is isotopic to the
unit torus away from the branch lines by smallness of the substitution,
and the square root is transported from the constant term one.
In the $i$th remaining factor take degree $m_i$, using its last monomial
$h_i$ times. Balance of powers of $Y_j$ requires $m_i+h_{i-1}=n$
independent of $i$, giving $h_i=n-m_{i+1}$ and
$m_i-h_i=m_i+m_{i+1}-n$. This proves \eqref{eq:trinomega}.
For fixed $n$ one has $m_i\le n$, and each multinomial coefficient
$(1/2)_{m_i}/(h_i!(m_i-h_i)!)$ is at most $2^{m_i}$. This also proves
the convergence assertion by expansion at $P=0$.
\end{proof}

In the notation of HLTY (12) the diagonal coefficients after normalization
are one. The two others in row $i$ are
$\alpha_i=-A_i Z_i$ and $\beta_i=-A_i A_{i+1}Z_i$.
Thus $Z_i=-\alpha_i\alpha_{i-1}/\beta_{i-1}$ and
$Z_4=\prod_i\beta_i/\prod_i\alpha_i$. These are precisely the
coordinates for HLTY (17). The nine GKZ columns are
$(e_i,\operatorname{exp}(Y_j/Y_i))$ for $1\le i,j\le3$, using the
two torus variables above, and the parameter vector is
$(-1/2,-1/2,-1/2,0,0)$. HLTY, Propositions~3.1, 3.6 and Theorem~7.1,
identify this system with the local six-line system on the common open.
Its solution rank is six. The six independent periods also follow from
Proposition~\ref{prop:six-lines}. The period image contains an open set
of the four-dimensional nonsingular period quadric, which spans its
ambient projective space. The pullback and algebraic prefactor above
apply to every local period by the same change of two-form.

\subsection{Logarithmic periods in the original coordinates}

For $|u|<1/4$ put
\[
 p_\nu(u)=\frac1\pi\int_0^\pi(1+2\sqrt u\cos s)^\nu\,ds
   =\sum_{k\ge0}\frac{\Gamma(\nu+1)u^k}
               {k!^2\Gamma(\nu-2k+1)},\qquad
 h_n(u)=\left.\partial_\nu p_\nu(u)\right|_{\nu=n}.
\]
The last series is used near nonnegative integral $\nu$.
For $w=\sqrt{1-4u}$ positive on $0<u<1/4$ define
\begin{equation}\label{eq:trinell}
 e_n(u)=-w^{2n+1}\int_{-1}^1
       \frac{(1-s^2)^n}{2^n(1-ws)^{n+1}}\,ds .
\end{equation}
This is $-2w^n Q_n(1/w)$ in the classical real Legendre convention.
Define four functions, initially for small positive $u_i,v$, by
\begin{align}
 L_i&=\sum_{n\ge0}v^n e_n(u_i)\prod_{j\ne i}p_n(u_j),\qquad
 L_v=\mathcal F\log v+
 \sum_{n\ge0}v^n\sum_i h_n(u_i)\prod_{j\ne i}p_n(u_j),
 \label{eq:trinlogs}\\
 q_i&=\exp(L_i/\mathcal F),\qquad q_v=\exp(L_v/\mathcal F).
 \label{eq:trinflat}
\end{align}
Here $q_i,q_v$ denote coordinates on the trinomial base. They differ from
the Fourier variables called $q_k$ in HLY (5.2).

\begin{lemma}\label{lem:trinelogs}
The $L_i,L_v$ are complex linear combinations of periods with constant
coefficients. At the cusp their logarithmic parts are respectively
$\mathcal F\log u_i$ and $\mathcal F\log v$, with holomorphic remainders
vanishing at the origin. At $v=0$ their exponentials satisfy
\begin{equation}\label{eq:trinboundary}
 q_i\big|_{v=0}=\frac{1-w_i}{1+w_i},\qquad
 \left.\frac{q_v}{v}\right|_{v=0}=\prod_i\left(\frac{1+w_i}{2}\right),
 \qquad w_i=\sqrt{1-4u_i}.
\end{equation}
On the binomial face $q_i=1$ identically if $u_i=1/4$.
\end{lemma}

\begin{proof}
Write $U_i=u_i\partial_{u_i}$ and $V=v\partial_v$. Every period satisfies
\begin{equation}\label{eq:trinhorn}
 \left[U_i^2-u_i(V-2U_i)(V-2U_i-1)\right]f=0,\qquad
 \left[\prod_i(V-2U_i)-v(V+1)^3\right]f=0 .
\end{equation}
Indeed, before taking periods let $D_i=d_i\partial_{d_i}$,
$s_i=d_i X_{i+1}/X_i$ and $g_i=((1-s_i)^2-4u_i s_i^2)^{-1/2}$.
The first operator with $V$ replaced by $D_i$ kills $g_i$, as seen from
its expansion in $s_i$. Also
$(D_i-2U_i)g_i=s_i(D_i+1)g_i$. Multiply the latter three identities and
use $\prod_i s_i=v$. After integration every $D_i$ acts as $V$ by
diagonal projectivity. These differentiations work for arbitrary periods.
Indeed cycles on the double plane may be taken away from the divisor
of the coordinate axes, branch and exceptional curves for the moving
part. The kernel of restriction of $H^2$ to this complement is spanned
by divisor classes by cohomology with supports, so its annihilator is
represented by cycles in the complement. Their compact projections can
be kept fixed locally as the sheets move. The pullback in
Proposition~\ref{prop:six-lines} identifies the moving rational spaces.
The operators in \eqref{eq:trinhorn} suffice for uniqueness of a
holomorphic solution up to scalar. At $u=0$ the second gives the
coefficients $[v^n]f(0,v)$ successively, and for fixed $n$ the first
three give every coefficient in $u$. We need no rank claim for this
shorter list of operators.

For fixed $n$, $e_n$ satisfies the first equation with $V=n$.
To see this, Rodrigues' formula and integration by parts give
\[
 e_n=-w^n\int_{-1}^1\frac{P_n(s)}{1/w-s}\,ds,\qquad
 p_n=w^nP_n(1/w),
\]
where $P_n$ is the Legendre polynomial. The second identity follows from
its generating function. The integral solves Legendre's equation in
$1/w$ by two integrations by parts, since the Legendre operators in
$x$ and $s$ agree on $(x-s)^{-1}$. Substitution gives the assertion.
Furthermore
\[
 e_n=p_n\log\frac{1-w}{1+w}
       +w^n\int_{-1}^1\frac{P_n(1/w)-P_n(s)}{1/w-s}\,ds .
\]
The last term is a polynomial in $w$ and tends to $2H_n$ as $u\to0$,
where $H_n=\sum_{k=1}^n1/k$. Indeed the difference of successive
integrals at $w=1$ is $2/n$ by
$(P_n-P_{n-1})/(s-1)=(P_n'+P_{n-1}')/n$.
Thus $e_n-p_n\log u$ is regular with constant $2H_n$.

For clarity, consider the shifted coefficient
\[
 C(n,k;\delta,\sigma)=
 \prod_i\frac{\Gamma(1+n+\delta)}
 {\Gamma(1+k_i+\sigma_i)^2
  \Gamma(1+n+\delta-2k_i-2\sigma_i)} .
\]
The sum of $C v^{n+\delta}\prod_i u_i^{k_i+\sigma_i}$ over $n,k_i\ge0$
satisfies \eqref{eq:trinhorn} to first order at zero shifts. The interior
recurrences follow from the gamma recursion, including its reciprocal
zeros. At $k_i=0$ the residual has a factor $\sigma_i^2$. At $n=0$
each of the three factors contributes either $\delta-2\sigma_i$ when
$k_i=0$ or a reciprocal gamma zero when $k_i>0$.
The $\delta$ derivative is $L_v$, and the $\sigma_i$ derivative is $L_i$
by the just established constant $2H_n$ and uniqueness for the
one-variable recurrence. These comparisons are valid coefficientwise.
The formulas converge locally for small $|v|$ since the Legendre
polynomials and their polynomial divided differences on compact sets
grow at most exponentially in $n$, and the integral for $h_n$ has the
same bound. The polynomial formula for $e_n$ remains regular at $w=0$.

To see that these solutions belong to the six-dimensional period system,
let $c(m,n)$ be the coefficient in \eqref{eq:trinomega} written with
gamma factors, with $(1/2)_a=\Gamma(1/2+a)/\Gamma(1/2)$.
Use $\Omega_j^{(1)}=\partial_{\rho_j}
 \sum_{a\in\mathbb Z_{\ge0}^4} c(a+\rho) Z^{a+\rho}|_{\rho=0}$.
These are the first logarithmic solutions of HLY, Proposition~4.5.
The local normalization is
$\Omega_j^{(1)}/\Omega=\log(Z_j/4)+o(1)$ for $j\le3$, and
$\Omega_4^{(1)}/\Omega=\log P+o(1)$ by the digamma duplication formula.
Since $Z_j\sim-4\sqrt{u_j}$ and $P/v\to1$ at the full origin, choose
$\log(-1)=\pi i$ in the first three ratios. Uniqueness in
\eqref{eq:trinhorn} applies also on the square-root cover, since
a positive half-integral exponent has nonzero square. Comparing
logarithms and constants there gives
\begin{equation}\label{eq:trinmatch}
 \frac{L_i}{\mathcal F}=2\frac{\Omega_i^{(1)}}{\Omega}-2\pi i,
 \qquad \frac{L_v}{\mathcal F}=\frac{\Omega_4^{(1)}}{\Omega}.
\end{equation}
In particular our $q_i$ are squares of the first three HLY exponentials
$Q_i$ and $q_v=Q_4$. Finally $e_0=\log((1-w)/(1+w))$ and
$h_0=\log((1+w)/2)$, the latter by factoring
$1+2\sqrt u\cos s$ into a constant times conjugate linear factors
in $e^{\pm is}$ and integrating their logarithms. This proves
\eqref{eq:trinboundary}. Every $e_n$ vanishes at $w=0$ by
\eqref{eq:trinell}.
\end{proof}

\paragraph{Branches at a binomial and beyond.}
The explicit continuations used here take $w_i=+i\sqrt{4u_i-1}$ if
$u_i>1/4$ at the cusp. To justify this even for $h_n$, set
$a=(1+w)/2$, $b=\sqrt u/a$. Factoring as in the proof gives
\[
 h_n=p_n\log a+2\sum_{k=1}^n\frac{(-1)^{k-1}b^k}{k}
 [t^k](1+\sqrt u(t+t^{-1}))^n .
\]
This follows first for $|b|<1$ by Fourier expansion and then by
continuation. Thus $h_n$ has at most exponential growth on compact
sets along the indicated paths, including $w=0$. The analogous fact for
$e_n$ follows from its divided difference formula. In particular
the limits in \eqref{eq:trinboundary} are valid at all seven cusps.

The periods themselves extend locally on the square-root cover at a
single binomial specialization, with the other parameters regular and
$v\ne0$ small. To check this in the model of
Proposition~\ref{prop:k3}, put that factor last. After resolving the
persistent nodes the four extra nodes occur at corners of the grid
$U=0$. There $V$ is a unit and $U/V$ is a product of two local
coordinates. Absorb the other, invertible branch factor in the cover
coordinate. Locally this gives $st=y^2-\lambda$, up to units and a
choice of sign, where $\lambda$ has a simple zero in $1-4u_3$.
After $\lambda=r^2$, blowing up the ideal $(s,y-r)$ gives a simultaneous
resolution. The charts have $y=r+sk$, $t=k(2r+sk)$, or
$y=lt-r$, $s=l(lt-2r)$, respectively. The two-form is regular and
nonzero in the fibre charts by cancellation in $ds\wedge dy/s$.
Thus a fixed rational cycle gives a rational cycle on specialization,
and the same holds for complex linear combinations. We only use the
local statement on a chosen sheet.

\subsection{The quadric and the rational structure}

Define
\begin{equation}\label{eq:trincoord}
 t_i=\frac{L_i}{2\pi i\mathcal F},\qquad
 t_v=\frac{L_v}{2\pi i\mathcal F},\qquad
 t_0=2t_v+\sum_i t_i,\qquad
 D(t)=t_0^2-\sum_i t_i^2 .
\end{equation}
We use one common normalization $(2\pi i)^{-2}$ on the periods of the
two-form. In particular $\mathcal F$ is a rational period.

\begin{proposition}\label{prop:trinquad}
The six functions
\begin{equation}\label{eq:trinbasis}
 \mathcal F,\quad \mathcal F t_0,\quad
 \mathcal F t_1,\quad \mathcal F t_2,\quad \mathcal F t_3,\quad
 \mathcal F D(t)
\end{equation}
form a basis of the complex period space of the ambient family.
\end{proposition}

\begin{proof}
Here is an argument using polarization and the indicial equations. It
avoids inferring a quadratic identity from a finite series comparison.
Use the six-dimensional space of period functions on the universal
cover, with the nondegenerate symmetric pairing transported from the
moving cohomology. Put $f=\mathcal F$ and use the four other periods
$g_j=f\Omega_j^{(1)}/\Omega$. By \eqref{eq:trinmatch} the monodromies
around the four coordinate divisors in $Z$ independently translate
$g_j$ by $2\pi i f$ and fix the other three and $f$.
This also shows independence. Invariance of the pairing implies
$(f,f)=0$ and $(f,g_j)=0$ for every $j$, by translating an index
different from $j$. Hence these five periods span $f^\perp$.
Complete them by a sixth period $h$ with $(f,h)\ne0$. Isotropy of the
holomorphic two-form gives a quadratic relation in the six functions
with matrix the inverse Gram matrix. Its first row before inversion has
only a last entry. Consequently the relation solves for
$h/f$ as a polynomial of degree two in $g_j/f$, with nondegenerate
quadratic part.

Write $B$ for the symmetric matrix of that quadratic part and
$e_1,\ldots,e_4$ for the coordinate vectors. The indicial terms of the
nine equations in HLY (4.3) give, for distinct $i,j,k$ in $\{1,2,3\}$,
\[
 B(b_{ij},b_{ik})=B(a_i,a_j)=B(b_{ij},a_k)=0,\qquad
 a_i=e_4-e_i,\quad b_{ij}=e_i+e_j-e_4.
\]
Indeed apply the equations to $\Omega h/f$ and keep the constant power
of $Z$ in its logarithmic expansion. In the basis $(e_4,a_1,a_2,a_3)$
put $c_i=B(e_4,a_i)$. Since $b_{ij}=e_4-a_i-a_j$, the last equations
give $c_k=0$, and the first then give $B(a_i,a_i)=-B(e_4,e_4)$.
Thus in the original basis $B$ is a nonzero multiple of
\[
 M=\mathbf 1\mathbf 1^t-\operatorname{diag}(1,1,1,0),
 \qquad \mathbf 1=(1,1,1,1)^t.
\]
Substituting \eqref{eq:trinmatch} shows that $h/f$ is a nonzero multiple
of $D(t)$ plus an affine function of $t$. This proves the proposition.
\end{proof}

\paragraph{A support check for the Frobenius derivatives.}
For use below we give a direct check of the part of HLY,
Proposition~4.5, involving differentiation. Regard $c$ on the full
integer lattice with a small symbolic shift. Write
$A_i=n-m_i$, $B_{ij}=m_i+m_j-n$ for the six denominator arguments
before adding one. Denote a shift by $-e_i$ in the argument of $c$ by
a subscript $-i$, and use repeated subscripts for simultaneous shifts.
With all variables shifted the gamma recursion gives
\begin{align*}
 B_{ij}B_{ik}c&=(m_i-1/2)(A_i+1)c_{-i},\\
 A_j A_k c&=(m_i-1/2)(B_{jk}+1)c_{-i,-4},\\
 B_{ij}A_k c&=(m_i-1/2)(m_j-1/2)c_{-i,-j,-4}.
\end{align*}
These are the coefficient identities for the nine operators of HLY
(4.3). At an unshifted lattice point outside the nonnegative orthant
at least two denominator arguments are negative. If $m_i<0$ use
$m_i=B_{ij}+A_j=B_{ik}+A_k$. If $n<0$ use
$n=A_i+A_j+B_{ij}$ for all three pairs. When exactly two arguments
are negative their types are $A_i,A_j$, $B_{ij},B_{ik}$, or
$B_{ij},A_k$ with the indices distinct. The two differentials are
orthogonal for $M$ in all three cases. Thus reciprocal gamma zeros
kill the first derivatives and also the second derivative contracted
with $M$ outside the orthant. This proves that truncation introduces
no boundary terms. The differentiated series converge near zero.
Indeed reciprocal gamma derivatives at negative factorials introduce
the corresponding reflected factorials in the numerator. Balance
$\sum_i A_i+\sum_{i<j}B_{ij}=\sum_i m_i$ then bounds each factorial
ratio exponentially by multinomial estimates, with at most polynomial
losses from fixed shifts and harmonic numbers.

\paragraph{The constant in the quadratic relation.}
The argument also recovers HLY (4.6) in their normalization. In fact put
$G_j=\Omega_j^{(1)}$ and let $G^{(2)}$ be $-\tfrac12$ times the sum of
the second Frobenius derivatives contracted with $dM$, as in HLY,
Proposition~4.5. Then
\[
 (2G^{(2)}+d\pi^2\Omega)\Omega+d\sum_{j,k}M_{jk}G_jG_k=0 .
\]
To check this, the left side divided by $\Omega$ is a period in the
$Z$ normalization by Proposition~\ref{prop:trinquad}. Its constant
power of $Z$, including all logarithms, is zero. Indeed contracting the
Hessian of $\log c(\rho)$ at zero with $M$ gives $6\psi'(1)=\pi^2$,
where $\psi=\Gamma'/\Gamma$. The first three numerator terms have zero
diagonal weight, and each of the six denominator forms has square
$-1$ under $M$. The constant powers including logarithms of the six
basis solutions are independent, so the identity follows.

\begin{theorem}\label{thm:trinmonomials}
On the seven curves put $Q=\exp(2\pi i\tau)$ with $X_\ell(\tau)=R(x)$
as in \eqref{eq:univ-param}, and set $\zeta=e^{\pi i/3}$.
Take positive real roots of $Q$ near positive $x=0$ whenever fractional
powers occur. The following are identities of germs.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lllll@{}}
\toprule
Curve & $q_1$ & $q_2$ & $q_3$ & $q_v$\\
\midrule
VIII-6 & $\zeta^{-2}$ & $\zeta^{-1}$ & $\zeta^{-1}$ & $\zeta^2Q^{1/2}$\\
VII-14a & $Q^2$ & $Q^2$ & $1$ & $-Q$\\
VII-14b & $-Q$ & $-Q$ & $1$ & $Q^{1/2}$\\
VII-2a & $-i$ & $-i$ & $1$ & $i Q^{1/4}$\\
VII-2b & $\zeta^{-1}$ & $\zeta^{-1}$ & $1$ & $\zeta Q^{1/6}$\\
VII-34 & $Q$ & $Q$ & $1$ & $Q^2$\\
IX-6 & $Q^{2/3}$ & $\zeta^{-2}$ & $1$ & $\zeta Q^{1/3}$\\
\bottomrule
\end{tabular}
\end{center}
Use the order of factors of Section~\ref{sec:setup}, with the binomial
last and the single factor first for VIII-6.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:rankthree} implies that each period divided by
$\mathcal F$ on one of these curves is a polynomial in $\tau$ of
degree at most two with complex constant coefficients. This applies
also on the binomial face by the local resolution above.
Each $t_i,t_v$ is $O(1+|\log x|)$ on a radial approach to zero by
\eqref{eq:trinboundary} and the regular remainders. Since
$Q\sim R(x)$ and $R$ has positive order, the quadratic coefficients
vanish. Exponentiating now determines each function from its leading
term. More explicitly, if $R\sim c x^d$ and $q\sim a x^b$,
the result is $a(Q/c)^{b/d}$ with the root asymptotic to $x^b$.
The leading terms of the four coordinates are obtained by inserting
$u_i,v$ into \eqref{eq:trinboundary}, using $q_i\sim u_i$ at a
vanishing $u_i$. For example VII-2a has
$u_1,u_2\to1/2$, $v\sim x/2$, whence $q_1,q_2\to-i$ and
$q_v\sim ix/8$. Here $R\sim x^4/4096$. For VIII-6 the three
$u_i$ tend to $1,1/3,1/3$, with $v\sim x/3$ and
$R\sim x^2/81$, giving $q_v\sim\zeta^2x/9$. The other rows follow
by the same substitutions.
\end{proof}

\begin{theorem}\label{thm:trinrational}
With the modular input in Theorem~\ref{thm:rankthree} for VII-34,
\eqref{eq:trinbasis} is a basis over $\mathbb Q$ of rational period
functions. At every regular point reached by continuation where
$\mathcal F\ne0$, including a single binomial specialization as above,
the geometric Picard number is
\begin{equation}\label{eq:trinpicard}
 \rho=22-\dim_{\mathbb Q}
 \langle 1,t_0,t_1,t_2,t_3,D(t)\rangle_{\mathbb Q}.
\end{equation}
\end{theorem}

\begin{proof}
Use the four local monodromies in $(u_1,u_2,u_3,v)$.
On $t=(t_0,t_1,t_2,t_3)$ their translations are
$e_0+e_i$ and $2e_0$, respectively, by
Lemma~\ref{lem:trinelogs}. The common invariant space in the
complex period functions is exactly $\mathbb C f$ by
\eqref{eq:trinbasis}, since these translations span four-space and
$D$ is nondegenerate. Each $ft_j$ solves a system of linear equations
specifying the differences under these monodromies. The matrices
are rational on the rational period space and the prescribed differences
are rational multiples of $f$. A consistent rational system has a
rational solution. Hence for some complex constant $c_j$ the function
$f(t_j+c_j)$ is a rational period.

Transport to VII-34 near small positive $x$ using the positive branches
and then specializing the binomial. The preceding table gives
$(t_0,t_1,t_2,t_3)=(6\tau,\tau,\tau,0)$ there, up to integral
translations. Every rational period restricts to the rational span of
$f,\tau f,\tau^2 f$ by Theorem~\ref{thm:rankthree}. Comparing constant
coefficients gives $c_j\in\mathbb Q$. Now the monodromy differences
of $fD(t)$ are rational linear combinations of the first five periods.
The same argument applies, with $D(t)=34\tau^2$ on VII-34 for the
displayed branches. This proves rationality, without using the
integral-basis conjecture of HLY, Conjecture~4.9.
Finally the kernel of the rational evaluation of periods at a point
is exactly the rational divisor space by the Lefschetz theorem on
$(1,1)$ classes. The ambient identically zero periods remain zero on
specialization, and every rational cycle transports locally across the
simultaneous resolution. This proves \eqref{eq:trinpicard}.
\end{proof}

\subsection{A converse and an infinite collection of algebraic curves}

The table exhibits a common geometric criterion. In the following
statement work on the branches from \eqref{eq:trinboundary}, with the
corresponding continued logarithms modulo integral translations.
We allow a single binomial specialization. We impose neither equality
among the three factors nor a prior modular parametrization.

\begin{theorem}\label{thm:trinrays}
Choose integers $m_v>0$, $m_i\ge0$ and roots of unity
$\epsilon_v,\epsilon_i$. For $m_i=0$ require $\epsilon_i\ne-1$,
and allow $m_i=0,\epsilon_i=1$ for at most one $i$.
The equations
\begin{equation}\label{eq:trinrays}
 q_i=\epsilon_i s^{m_i},\qquad q_v=\epsilon_v s^{m_v}
\end{equation}
define a unique germ in the chosen local chart at $s=0$. Its image
lies on an algebraic curve over $\overline{\mathbb Q}$. At regular
points sufficiently close to zero, with $s=e^{2\pi i\sigma}$, the
Picard number is $19$ unless $\sigma$ is imaginary quadratic, in
which case it is $20$. The parameter tuples at these latter points
are algebraic.

Conversely consider an analytic arc through $v=0$ with $v$ nonzero off
the origin and bounded $u_i$ tending to finite values in the indicated
charts. More precisely $w_i$ must have limit different from $-1$ and we take $w_i\to+1$ if $u_i\to0$. Suppose the arc is regular for the K3 construction off the
origin and has very general Picard number $19$. Allow finite ramification
to choose the square roots. Then, up to a local reparametrization,
its image is given by \eqref{eq:trinrays}.
\end{theorem}

\begin{proof}
If $m_i>0$ the initial value of $u_i$ is zero. Otherwise it is
$\epsilon_i/(1+\epsilon_i)^2$ and the initial $w_i$ equals
$(1-\epsilon_i)/(1+\epsilon_i)$. By \eqref{eq:trinboundary} the
Jacobian of $(q_1,q_2,q_3,q_v)$ in $(w_1,w_2,w_3,v)$ at this point
is triangular with nonzero diagonal
$-2/(1+w_i)^2$ and $\prod_i(1+w_i)/2$. The holomorphic inverse
function theorem proves existence and uniqueness. For the binomial
case the equation $q_i=1$ forces $w_i=0$ by the same uniqueness.
For $s\ne0$ small the excluded critical products are small and the
other smoothness conditions hold.

The four $t$ coordinates are $a+b\sigma$ with $a,b\in\mathbb Q^4$,
and
\[
 b=(2m_v+\textstyle\sum_i m_i,m_1,m_2,m_3),\qquad
 D(b)=(2m_v+\textstyle\sum_i m_i)^2-\sum_i m_i^2>0 .
\]
Thus the rational span in \eqref{eq:trinpicard} equals that of
$1,\sigma,\sigma^2$. Since $\mathrm{Im}(\sigma)>0$ this proves
the Picard assertion.

For algebraicity use the smooth projective family of
Proposition~\ref{prop:k3} on the ambient open or on its single
binomial stratum. The locus of Picard number at least $r$ is a
countable union of algebraic subsets defined over
$\overline{\mathbb Q}$. Indeed one may represent independent classes
by effective divisors after including an ample class and adding its
multiples. Use products of relative Hilbert schemes, stratified on
the relative Cartier loci by intersection matrices of nonzero
determinant, then take the images. The matrices are locally constant
in flat Cartier families by intersection theory. Their classes persist
under specialization over a smooth base by local topological
triviality and closedness of the Hodge condition along a branch
approaching a boundary point. Equivalently one can use the constructible
images alone and their closures, taking the dimension bound at general
points. All Hilbert schemes and these strata are defined over
$\overline{\mathbb Q}$.

In the present chart the projective period map is immersive by the
inverse function calculation for small nonzero $s$, also on the
binomial stratum by restriction. For fixed $r$ independent classes
including a polarization the period image lies in a quadric of
dimension $20-r$ by the Hodge index theorem. Locally there are only
countably many choices in a marking. Hence any algebraic stratum of
rank at least $r$ meeting this neighborhood has dimension at most
$20-r$ there, by the Baire category theorem. The analytic arc lies
in a single algebraic closure of dimension one for $r=19$, again by
countability and the identity theorem. For $r=20$ the strata are
zero-dimensional at the points in question. This proves both
algebraicity assertions. In particular varying a constant root of unity
gives infinitely many curves, since the possible limits at $v=0$ vary
over an infinite set whereas one such algebraic curve has finitely
many points there.

Conversely let $m_v,m_i$ be the orders of the four coordinates
$q_v,q_i$ on the arc. They are nonnegative with $m_v>0$. This uses
the nonzero units in \eqref{eq:trinboundary}, and $q_i/u_i$ is a unit
near $u_i=0$. On a sector with local parameter $x$,
$t=b\log x/(2\pi i)+O(1)$ with $b$ as above. By countability of rational
relations the dimension of the rational span of the six functions
in \eqref{eq:trinpicard} equals the very general dimension of their
values. It is therefore three. Now $D(t)$ has a nonzero squared
logarithm, and $1,t_v$ are independent with growth at most logarithmic.
It follows that $t_i=A_i+(m_i/m_v)t_v$ with $A_i\in\mathbb Q$.
Taking a local $m_v$th root of $q_v$ gives \eqref{eq:trinrays}.
\end{proof}

\paragraph{An explicit next family.}
For example fix $q_1=q_2=e^{-2\pi i/5}$ and $q_3=1$, leaving $q_v$
free. This rank-$19$ curve has $u_3=1/4$ and
\[
 u_1=u_2=u_* -2u_*(1-4u_*)v+O(v^2),\qquad
 u_*=\frac{3-\sqrt5}{2}.
\]
Indeed $\partial_v(L_i/\mathcal F)|_{v=0}=e_1-e_0=2w_i$ and
$\partial_{u_i}\log q_i|_{v=0}=1/(u_iw_i)$.
The curve has a different limiting tuple from the seven specified
germs. Its points with $q_v=e^{-2\pi\sqrt N}$ for sufficiently large
positive integers $N$ have Picard number $20$. This constructs new
targets for parametrization. The first moment on this germ is treated in Section~\ref{sec:singular}.

\subsection{A binomial chart for arithmetic calculations}

\begin{lemma}\label{lem:mirrorharmonic}
Set $u_i=s_i/(1+s_i)^2$, $v=t\prod_i(1+s_i)$ near $s_i=t=0$.
For $0\le k_i\le n$ define
\[
 A_{n,k}=\prod_i\binom n{k_i}^2,\quad
 B_{i,n,k}=2A_{n,k}(H_{n-k_i}-H_{k_i}),\quad
 B_{v,n,k}=2A_{n,k}\sum_i(H_n-H_{n-k_i}).
\]
Take all these coefficients to be zero outside that range. Then
\[
 \mathcal F=\sum_{n,k} A_{n,k}t^ns^k,\qquad
 g_j=\sum_{n,k} B_{j,n,k}t^ns^k,\qquad
 q_i=s_i\exp(g_i/\mathcal F),\quad q_v=t\exp(g_v/\mathcal F).
\]
In particular these are exactly the same coordinates as in
\eqref{eq:trinflat}, with no undetermined multiplicative constants.
\end{lemma}

\begin{proof}
Factoring $1+2\sqrt u\cos\theta$ in the integral for $p_\nu$ gives
$(1+s)^\nu p_\nu(s/(1+s)^2)=\sum_{k\ge0}\binom\nu k^2 s^k$
by taking a constant term. At $\nu=n$ differentiation gives the
coefficients for $g_v$, since the zeros for $k>n$ are double.
For $g_i$ substitute $u=s/(1+s)^2$ in the equation with $V=n$
in \eqref{eq:trinhorn} and multiply the solution by $(1+s)^n$.
The transformed equation is
$[\theta_s^2-s(\theta_s-n)^2]y=0$, $\theta_s=s\partial_s$.
Its solution $(1+s)^n e_n(u)$ has logarithmic part
$(1+s)^np_n(u)\log s$ and constant term $2H_n$ in the regular part.
The derivative at $r=0$ of
$\sum_{k\ge0}\binom n{k+r}^2s^{k+r}$ has exactly these properties,
using gamma factors for the binomial. The recurrence leaves only a
residual of order $r^2$ at $k=0$, and the terms $k>n$ have a double
zero. Uniqueness at the specified constant proves the formulas.
\end{proof}
\section{Changing the integration cycle forces CM at a regular contact}
\label{sec:contactcm}

The ordinary differential equation for the cusp period describes more than its own continuations. Other tori of convergence can represent different rational homology classes. Their first moments carry an additional contribution from the divisor classes.

\begin{theorem}\label{thm:wall-mot}
Use the hypotheses and the regular open of Theorem~\ref{thm:rankthree} over $\overline{\mathbb Q}$ and fix a local continuation $F_0=\rho Z_\ell(R)$ of the cusp period, with its lift $\tau$. For any locally flat rational two-cycle $s$, put
\[
 F_s=(2\pi i)^{-2}\int_s\omega,\qquad
 M_{k,s}=(2\pi i)^{-2}\int_s\eta_k.
\]
There is a polynomial $p_s\in\mathbb Q[t]$ of degree at most two, and for each $k$ a germ $B_{k,s}$ algebraic over $\overline{\mathbb Q}(x)$, such that
\begin{equation}\label{eq:wall-mot}
 F_s=p_s(\tau)F_0,\qquad
 M_{k,s}=\sum_{j=0}^2(P^{-1}v_k)_j\theta^jF_s+\frac{B_{k,s}}{\pi}.
\end{equation}
Here $B_{0,s}=0$. In particular $M_{1,s}=\alpha F_s+\beta\theta F_s+B_{1,s}/\pi$.

Suppose two such periods admit a common regular modular coordinate at a boundary point $w$, with $F_0(w)\ne0$, $\tau(w)\in\mathbb H$, and have equal limits but distinct germs there. The geometric fibre at $w$ may be singular. Then $\tau(w)$ is imaginary quadratic.

At a regular CM point $\tau_0=u+iv$ as in Theorem~\ref{thm:univcm}, write $p_s(t)=a+bt+ct^2$. With $A,C$ of that theorem,
\[
 \pi(M_{1,s}+AF_s)=C\big(a+bu+c(u^2+v^2)\big)+B_{1,s}.
\]
In particular the result is algebraic.
\end{theorem}

\begin{proof}
The moving part $I$ of Theorem~\ref{thm:rankthree} is rational of rank three. Its rational periods are spanned by $F_0,\tau F_0,\tau^2 F_0$, since the rational continuations of the cusp cycle already give three independent functions. Its orthogonal complement pairs trivially with $\omega$ and with all its derivatives along the line. This proves the assertion about $p_s$. Pair the projection formula from the proof of that theorem with $s$. The remaining term is $(2\pi i)^{-2}\int_{s_\perp}\eta_k$, identifying the rational orthogonal component with a cycle by duality.

We give the field of definition argument for this term. At a transcendental parameter in the chart the rational class $s_\perp$ has type $(1,1)$ and is represented by a rational combination of divisors. They may be taken over the algebraic closure of the function field embedded by this parameter. Indeed each divisor is defined over a finitely generated extension of that algebraically closed field. Spread it to a relative divisor on the constant surface over a smooth irreducible base over the smaller field, shrinking the base if necessary. Its topological class is constant on the connected complex base. A point over the smaller field therefore gives the same class. The finitely many divisors so obtained are defined over a finite extension of $\overline{\mathbb Q}(x)$. After passage to the corresponding cover and restriction to an open set, they spread to divisors in the family, whose classes are locally flat and hence give $s_\perp$ as a germ.

For a divisor $D$ the comparison of the first Chern class and the trace in algebraic de Rham and Betti cohomology gives
\[
 (2\pi i)^{-2}\int_D\eta_k
  =(2\pi i)^{-1}\operatorname{Tr}_{\rm dR}
             \big(\eta_k\smile c_1^{\rm dR}(D)\big).
\]
The trace belongs to this finite extension. Equivalently, one can apply the de Rham trace on the normalization of each curve. This proves the algebraicity in \eqref{eq:wall-mot}. At an algebraic parameter where the germ is finite its value is algebraic, by clearing denominators in a polynomial equation and removing any common factor from its coefficients.

At a contact, $p_{s_1}-p_{s_2}$ is a nonzero rational polynomial vanishing at $\tau(w)$. Since this root is nonreal, the polynomial is quadratic with negative discriminant. Finally,
$\theta\tau=(\theta R/R)/(2\pi i Z_\ell(R)\sqrt{G(R)})$.
Differentiating $p_s(\tau)F_0$ gives the factor
$p_s(\tau_0)-ivp_s'(\tau_0)=a+bu+c(u^2+v^2)$, as claimed.
\end{proof}

For example, when $z,c_i>0$ and
$z\prod_i(|b_i|+2\sqrt{c_i})<1$, the torus of radii $\sqrt{c_i}$ gives a series of this kind. The third integral can be performed on that torus by the absolutely convergent expansion. The two remaining circles lift by the holomorphic square root starting at $z=0$. They give flat integral cycles locally and the same argument works after differentiation in $z$. The radii may be held fixed locally by the strict inequality.

On a real interval with $\tau=iy$ and $F_s,F_0$ real, the linear coefficient of $p_s$ vanishes. Thus a nontrivial continuous change of branch from the cusp period forces $y_w^2\in\mathbb Q$, and the right branch has the form
\[
 F_s=F_0\big(1+\nu(y^2-y_w^2)\big),\qquad \nu\in\mathbb Q.
\]
The slope jump alone determines $\nu$ if $R'(w)\ne0$. With
$A_* =\pi(F_s'-F_0')(w)$ and $G=G_\ell(R(w))$ one obtains
\[
 \nu=-\frac{A_*\sqrt G}{\rho(w)y_w(R'/R)(w)}.
\]
This explains the quadratic form of the connection. The further equality
$\nu=\ell/(1+\ell y_w^2)$ in particular examples requires a separate calculation.
\section{Algebraic first moments on every rational ray}\label{sec:singular}

The torsion phases of Theorem~\ref{thm:trinrays} need not supply a
rational Hauptmodul. There is a way to obtain a series even in that
case. We give the constants as algebraic intersection data. Short
expressions in radicals would require further work.

\begin{theorem}\label{thm:intrinsic}
Let a smooth projective K3 surface over $\overline{\mathbb Q}$ of
geometric Picard number $20$ carry a nonzero algebraic two-form
$\omega$. Let $\eta\in F^1H^2_{\rm dR}$ be defined over
$\overline{\mathbb Q}$. For each rational cycle $s$ there are
algebraic numbers $\alpha$ and $C_s$ such that
\[
 (2\pi i)^{-2}\int_s(\eta-\alpha\omega)=C_s/\pi.
\]
Here $\alpha$ is independent of $s$. In a smooth algebraic family
one can take $\eta=\nabla_\partial\omega$ in any algebraic tangent
direction defined over $\overline{\mathbb Q}$.
\end{theorem}

\begin{proof}
Use divisors $D_j$ defined over $\overline{\mathbb Q}$ whose classes
form a rational basis of the divisor space. They exist by the
Hilbert scheme argument in Theorem~\ref{thm:trinrays}. Put
$G_{jk}=D_j\cdot D_k$, $c_j=c_1^{\rm dR}(D_j)$ and
$h_j=\operatorname{Tr}_{\rm dR}(\eta\smile c_j)$. The matrix $G$ is
invertible by the Hodge index theorem. The twenty $c_j$ and
$\omega$ form a basis of the $21$-dimensional space $F^1$, by
comparison and Hodge decomposition. Hence
\begin{equation}\label{eq:projectionCM}
 \eta=\alpha\omega+\sum_j (G^{-1}h)_j c_j,\qquad
 C_s=\frac1{2i}\sum_j (G^{-1}h)_j(s\cdot D_j).
\end{equation}
The second equality uses the comparison factor $2\pi i$ for
$c_1^{\rm dR}$. All coefficients are algebraic. Griffiths
transversality gives the last assertion.
\end{proof}

\begin{theorem}\label{thm:forallrays}
On each germ of Theorem~\ref{thm:trinrays}, for every imaginary
quadratic $\sigma$ sufficiently high in the upper half-plane,
there are algebraic $\alpha,C$, $C\ne0$, such that
\begin{equation}\label{eq:CMrays}
 \sum_{n\ge0}(n-\alpha)v^n\prod_{i=1}^3 T_n(1,u_i)=C/\pi .
\end{equation}
All four parameters are algebraic. The constants are given by
\eqref{eq:projectionCM} with $\eta=\nabla_{v\partial_v}\omega$ at
fixed $u_i$ and $s$ the cusp torus. In particular these are
identities of absolutely convergent series.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:trinrays} supplies algebraic parameters and Picard
number $20$. The family and the indicated tangent are algebraic,
also on the binomial stratum. Boundedness of the $u_i$ and $v\to0$
give normal convergence by the estimate of
Corollary~\ref{cor:univtowers}. Theorem~\ref{thm:intrinsic} therefore
gives the formula. It remains to exclude $C=0$.

Write $[t,t']=t_0t'_0-\sum_{j=1}^3t_jt'_j$,
$D(t)=[t,t]$ and $y=\operatorname{Im} t$. In the rational period
coordinates of Theorem~\ref{thm:trinrational} the normalized form
$(2\pi i)^{-2}\omega$ has vector $f n$ with
\[
 f=\mathcal F,\qquad n=(1,t,D(t)).
\]
On this space the pairing is a nonzero multiple of
\[
 B((x,t,w),(x',t',w'))=2[t,t']-xw'-x'w.
\]
Indeed the period image contains an open subset of the displayed
quadric by the inverse function calculation, and the quadric is
irreducible. The multiplier cancels in orthogonal projections.
The cusp torus, paired with a vector, extracts its first coordinate
on this moving space, because it does so on the entire open set of
periods. Its possible other components pair trivially with derivatives
of the ambient period. At Picard number $20$ the transcendental
complex plane is spanned by $n,\bar n$ and $B(n,\bar n)=4D(y)$.
For $\partial=v\partial_v$ the projection of $\partial n$ on
this plane is
\[
 \frac{B(\bar n,\partial n)}{B(\bar n,n)}\,n
 =-\frac{i[y,\partial t]}{D(y)}\,n ,
\]
since $B(n,\partial n)=0$. The derivative of $f$ contributes only
in that plane. The first coordinate of the complementary projection
of $\partial(fn)$ is therefore
\begin{equation}\label{eq:nonzero}
 C/\pi=i f\,[y,\partial t]/D(y).
\end{equation}
This calculation is unchanged on the resolved binomial face, where
the tangent keeps that factor fixed.

On a ray $t=a+b\sigma$ as in Theorem~\ref{thm:trinrays}.
At fixed $u_i$, the regular parts of the logarithms give
$2\pi i\partial t=(2,0,0,0)+O(v)$ uniformly near the chosen
boundary tuple. In fact at a vanishing $u_i$ the only singular
term in $2\pi i t_i$ is $\log u_i$, which this derivative kills.
Consequently
\[
 C=\frac{f}{\operatorname{Im}\sigma}
        \frac{b_0+O(v)}{D(b)}.
\]
Since $b_0,D(b)>0$ and $f\to1$, the required nonvanishing follows.
\end{proof}

\paragraph{A real family for every denominator.}
Let $d\ge3$, $\xi=\exp(-2\pi i/d)$, and take
\[
 q_1=q_2=\xi,\quad q_3=1,\quad q_v=\xi^{-1}s,\qquad
 s=e^{-2\pi\sqrt N}.
\]
For every sufficiently large positive integer $N$ the parameters
and constants in \eqref{eq:CMrays} are real algebraic, and
\[
 u_3=\tfrac14,\quad u_1=u_2=U-2U(1-4U)v+O(v^2),\quad
 U=\frac{1}{4\cos^2(\pi/d)},\quad v=8\cos^2(\pi/d)s+O(s^2).
\]
For the reality assertion let $w$ be purely imaginary near
$i\tan(\pi/d)$. For real $v$ the functions $e_n$ are purely
imaginary by \eqref{eq:trinell} and symmetry of the interval. Thus
$q_1=\xi$ is a real phase equation in $u_1=u_2$ with nonzero
derivative at $v=0$. On these branches
$h_n(-w)-h_n(w)=e_n(w)$, interpreting $h_n$ as a function of $w$.
Indeed both sides satisfy the homogeneous first Horn equation at
$V=n$ since the inhomogeneous terms of the differentiated equation
cancel. The analytic odd solution at $w=0$ is unique up to scale
(the exponents are $0,2n+1$). Near $w=1$ the formula for $h_n$ in
the branch calculation gives logarithmic coefficient $p_n$ in
$h_n(-w)-h_n(w)$, the same as for $e_n$. The identity follows by
continuation. Hence $2L_v+L_1+L_2+L_3$ is real for $v>0$ small.
The sign of $\xi q_v$ is positive by \eqref{eq:trinboundary},
so solving for $s$ gives real positive $v$. The two displayed
asymptotics follow from the boundary values and derivatives used for
the fifth-root example. The formula for $C$ is real by
\eqref{eq:nonzero}, since $y=(2\sqrt N,0,0,0)$ and $t_0$ is purely
imaginary along real positive $v$ at fixed real $u_i$.
Then $\alpha$ is real by \eqref{eq:CMrays}. In particular
$C\sim1/(2\sqrt N)$. The resulting family contains the fifth-root
germ at $d=5$. Distinct limiting values of $U$ distinguish
infinitely many normalized germs. This argument does not decide
equivalence of individual formulas under modular transformations.
\subsection{An explicit range and a convergent construction}
We now make the preceding real family effective. This also gives
a way to compute the weights without first exhibiting divisors.

\begin{corollary}\label{cor:effective}
In the real denominator family one may take \emph{every} $d\ge3$
and $N\ge9$, both integers. Write $\theta=\pi/d$, $s=e^{-2\pi\sqrt N}$,
$v_0=8\cos^2(\theta)s$. The solution lies in
\[
 u_1=u_2=(4\cos^2\phi)^{-1},\quad u_3=1/4,\quad v=v_0e^z,
 \qquad |\phi-\theta|\le 1/100,\quad |z|\le1/10.
\]
Put
\[
 \delta_i=L_i/f+2\mathrm i\phi_i,\qquad
 \delta_0=2(L_v/f-\log v-\textstyle\sum_i h_0(u_i))
              +\sum_i\delta_i
\]
where $w_j=\mathrm i\tan\phi_j$, $\phi_1=\phi_2=\phi$, $\phi_3=0$.
Then the following expressions are real algebraic, with $C>0$,
and give the identity in \eqref{eq:CMrays}.
\begin{equation}\label{eq:effective}
 C=\frac{f(2+\partial_z\delta_0)}{4\sqrt N},\qquad
 \alpha=\partial_z\log f-\frac{2+\partial_z\delta_0}{4\pi\sqrt N}.
\end{equation}
Here $\partial_z$ varies the logarithm of $v$ at fixed angles.
\end{corollary}

\begin{proof}
Allow the three angles to vary independently. Set
$\theta_1=\theta_2=\theta$, $\theta_3=0$. Since
$e_0=-2\mathrm i\phi_i$ and $2h_0+e_0=\log u_i$, the four period
conditions reduce to the fixed point equations
\begin{equation}\label{eq:iter}
 \phi_i=\theta_i+\delta_i/(2\mathrm i),\qquad
 z=\sum_i\log(\cos\phi_i/\cos\theta_i)-\delta_0/2 .
\end{equation}
Use logarithms continuous from the central angles. The last equation of this system is
$2\pi i t_0=2\log s$. We verify contraction as well as local
invertibility in all four variables.

On the larger complex polydisc of radii $0.02$ in each angle and
$0.2$ in $z$ one has $|v|<8\cdot10^{-8}$, $|\tan\phi_i|<2$ and
$|\operatorname{Re}w_i|<0.12$. For example
$|\cos\phi_i|\ge\cos(\pi/3+0.02)>0.48$, so the bound on the
derivative of the tangent gives
$|\tan\phi_i-\tan\theta_i|<0.09$.
By \eqref{eq:trinell}, the constant term and the continued formula
for $h_n$ one obtains, suppressing the angle index,
\[
 |p_n|\le4^n,\quad |e_n|\le5\cdot3^n,\quad
 |h_n|\le(3+2n)8^n .
\]
Indeed $|1-ws'|\ge0.88$ for $-1\le s'\le1$ and
$|w|^2/(2\cdot0.88)<3$. In the finite Fourier formula for $h_n$
the logarithm has modulus below three,
$|b|^2=|(1-w)/(1+w)|<4$, and the sum of the moduli of the
Laurent coefficients is at most $4^n$.

For explicit error bounds put $r=128|v|$, so $r<1.0241\cdot10^{-5}$.
Then $|f-1|\le r/(2-r)$, while
\[
 |\delta_i|\le\frac{8}{|f|}\frac{r}{2-r}<5\cdot10^{-5},
\]
\[
 \left|\frac{L_v}{f}-\log v-\sum_i h_0(u_i)\right|
 \le\frac1{|f|}\left(3\sum_{n\ge1}(3+2n)r^n+
                   \frac{9r}{2-r}\right)<4\cdot10^{-4}.
\]
In particular $|\delta_0|<0.001$.
On the closed polydisc of half the radii, Cauchy's estimate for
each angular derivative thus gives bounds $0.005$ for $\delta_i$
and $0.1$ for $\delta_0$. The bounds for $\partial_z$ are ten times
smaller. The right side of \eqref{eq:iter} maps this smaller
polydisc into itself, since $|\tan\phi_i|<2$. In the norm
$\max(\max_i|\Delta\phi_i|,|\Delta z|/10)$ the first three row
bounds for its derivative are at most $0.01$ and the last is at
most $(6+0.2)/10$. This proves contraction and invertibility of
the Jacobian of the residual equations. Those equations differ
from the logarithmic period equations only by constant nonzero
row factors.

Iteration from the centre preserves real angles and $z$, by the
conjugation identities just proved. The third angle stays zero
and the first two stay equal. The common angle is positive, since
$\delta_1$ vanishes when $\phi_1=0$ and its angular derivative
is small on the real segment from zero to $\phi_1$. The same
bounds apply along this segment by taking centres in $[0,\pi/3]$
and holding $|v|$ fixed. All critical products have modulus at
most $64|v|<1$. Varying $s$ towards zero keeps these bounds, so
the periods are on the continued cusp chart. The inverse and
dimension argument of Theorem~\ref{thm:trinrays} applies at the
fixed point itself. Thus it has Picard number twenty and algebraic
parameters. Finally $2\pi i\partial_z t_0=2+\partial_z\delta_0$
and $\operatorname{Im}t=(2\sqrt N,0,0,0)$. Substitution in
\eqref{eq:nonzero} gives \eqref{eq:effective}. Positivity follows
from the above derivative bound and $f>0$. Algebraicity follows
from Theorem~\ref{thm:intrinsic}.
\end{proof}

\paragraph{The fifth roots.}
Take $d=5$, $N=9$. Use the unique fixed point
\eqref{eq:iter} and define the constants by \eqref{eq:effective}.
In the original binomial notation the exact identity is
\[
 \sum_{n\ge0}(n-\alpha)\Cen T_n(1,u_1)^2(v/2)^n=C/\pi.
\]
For identification only, decimal approximations are
\[
 \begin{aligned}
 u_1&\simeq 0.381966025000778816,&
 v&\simeq3.409942792612499\cdot10^{-8},\\
 \alpha&\simeq-0.05305161902495487,&
 C&\simeq0.16666668939962491 .
 \end{aligned}
\]
The implicit definitions specify the
algebraic numbers. The same construction at $d=4,6$ gives VII-2a
and VII-2b, respectively, with $\tau=d\sigma$ by
Theorem~\ref{thm:trinmonomials}. Therefore the index $N$ used
here for $\sigma=i\sqrt N$ differs from the index of the modular
specialization $\tau=i\sqrt{N_{\rm mod}/\ell}$ in
Corollary~\ref{cor:univtowers}. For these two rows
$N_{\rm mod}=2d^2N$.

\input{phases}
\section{Scope and further questions}
The local characterization uses a branch with bounded normalized
parameters and one binomial factor at most. Other boundary charts,
multiple binomials, and explicit expressions for the divisors in
\eqref{eq:projectionCM} remain to be studied. For $d=5$ an effective
next step is to determine an equation for the image in $(u_1,v)$ and
to compute a basis of divisors at one CM point. Algebraicity of the
germ does not give a rational function of the Fourier variable.
A separate issue in applying \eqref{eq:univcm} is whether a path of
analytic continuation preserves the cycle represented by the series.

\section*{Code and reproducibility}
The complete R10 archive, including the manuscript sources, code, input data and reference outputs, is deposited at \href{https://doi.org/10.5281/zenodo.25706167}{DOI 10.5281/zenodo.25706167}. The material for this study is in \path{Code/II/}. The principal entry points are \path{Code/II/mirror_check.py}, \path{Code/II/real_rays.py}, \path{Code/II/three_phases.py}. The archive README and \path{Code/check_R10.sh} describe the cross-paper checks. Finite computational checks do not by themselves prove the geometric or motivic assertions.
The versioned public equation catalogue, including proof locations and status, is available in the \href{https://github.com/sapinedamo/supercongruences-atlas/tree/7eef4391721ea52598e247036ce3455978398a38/catalog/seven-lines/evaluations}{Supercongruences Atlas (Seven Lines)}. The DOI archive supplies the remaining study-specific materials.

The accompanying file \texttt{mirror\_check.py} uses Python and
\texttt{mpmath} 1.3.0. Running it checks the seven coordinate rows
at two rational arguments, the period transformation at one additional
point and a transverse projection test. The script \texttt{real\_rays.py} writes
\texttt{real\_rays.csv} for $3\le d\le12$,
$N=9,10,11,16,25$ and compares 45 significant figures at two
working precisions. For $d=4,6$ it checks all four quantities
against the independent level-two modular transfer from \cite{SL}.
The script \texttt{three\_phases.py} computes 200 examples of
Theorem~\ref{thm:threephases}, comparing 40 significant figures at
two precisions and substituting back into all four mirror coordinates.
The last columns record the lattice predictions of the companion
study. These are numerical regression tests. No proof uses a numerical tolerance. The modular input and
its independent finite checks are identified in \cite{SL} and the
associated \href{https://doi.org/10.5281/zenodo.25697879}{Zenodo record}.

\section*{Preparation and review}
This research manuscript was assembled with assistance from OpenAI ChatGPT
and Codex for mathematical development, checking and exposition.
Parts of the manuscripts have been reviewed by the authors; further independent scrutiny is welcome.

\end{document}

%% file: master.tex
\clearpage
\section*{From one generating function to two arithmetic questions}
\label{map:all}
\providecommand{\dual}[2]{#1}
\noindent Our objective is to determine which information about a series
survives a change of integration cycle, a modular restriction, or a
finite truncation. Each arrow denotes a mathematical connection.
The logical inputs to the proofs in this paper appear separately
in Section~2. Shading marks the starting point and the main outcomes.
\begin{center}
\input{programme}
\end{center}
\noindent For $a_n=z(x)^n\prod_{i=1}^d T_n(b_i(x),c_i(x))$ the entire diagram starts with
\[
 \mathcal G_d(x,y)=\sum_{n\ge0}a_n y^n=
 {\rm CT}_{r_1,\ldots,r_d}\frac{1}{1-yz(x)\prod_i(r_i+b_i+c_i/r_i)} .
\]
The earlier one-variable generating function is exactly $F=\mathcal G_d(x,1)$.
Taking $(y\partial_y)^k$ before setting $y=1$ gives every moment $M_k$,
including $J=M_1$. Differentiating in $x$ also changes the trinomials.
That distinction accounts for the left column. Equality with the real
integral follows from uniform convergence on the chosen torus.
\clearpage
\section*{How to read the diagram}
\noindent\textbf{Top row.} When $b_i\ne0$, set
\[
 u_i=c_i/b_i^2=s_i/(1+s_i)^2,\qquad
 v=yz\prod_i b_i=t\prod_i(1+s_i).
\]
Factoring $(1+r)(1+s_i/r)$ before taking its constant term gives
\[
 \mathcal G_d=\sum_{n\ge0}v^n\prod_i T_n(1,u_i)
 =\sum_{n\ge0}t^n\prod_i\left(\sum_{k=0}^n\binom nk^2s_i^k\right)=f .
\]
The first equality uses homogeneity. At $b_i=0$ one retains the
polynomial expression, or takes a removable limit after multiplying by
the scale factors. This includes even-term specializations. No division
by a zero trinomial coefficient is required. The restriction $d=3$
belongs to the middle column. Products with more factors still have
the generating function and the digit calculus.

\medskip\noindent\textbf{Middle column.} With three factors, one angular
integration leaves a double cover whose desingularization is a K3
surface on the regular locus. The four parameters are $v,u_1,u_2,u_3$.
The cyclic six-line presentation identifies the relevant rank-six
system. The rational directions of Theorem~\ref{thm:trinmonomials}
and its converse explain how a rank-three moving part occurs.
At CM the rational transcendental plane has dimension two. The
quadratic period relation gives rational information. Computing an
integral discriminant additionally requires a lattice and its
saturation. The CM construction in Theorem~\ref{thm:threephases} works
without selecting a genus-zero Hauptmodul in advance. Three independent rational phases produce both
signs of the base. The integral study shows that the two signs can
give different K3 surfaces even with equal discriminants.

\medskip\noindent\textbf{Left column.} On a regular branch the period of
a second rational cycle is $p(\tau)$ times the reference period, by
Theorem~\ref{thm:wall-mot}. The algebraic part of the first moment
contributes separately. In the companion study of real cycles the
five nonzero corrections occur on VIII-6, VII-14b, VII-2a, VII-2b
and IX-6. On VII-14b the polynomial, up to the branch sign, is
$7\tau^2-4\tau+1/2$. For $\tau=u+iv'$ the factor multiplying the
reference CM value is $7|\tau-2/7|^2-1/14$. This vanishes along one
whole arc. On VIII-6 the specialization $x=9/7$ yields
\[
 \sum_{n\ge0}(140n+39)
 \frac{T_n(2,49)T_n(24,294)^2}{(-60000)^n}
 =\frac{5750\sqrt3}{63\pi}.
\]
This identity is labelled N16 in the companion studies. Its numerical
precursor is \cite[Remark 8.4, (8.3)]{SL}.

\medskip\noindent\textbf{Right column.} Frobenius acts on the formal
coordinates before specialization. A block consists of the indices
$p^rh\le n<p^r(h+1)$. Its first moment requires a derivative transverse
to the curve. On VIII-6 this derivative and the modular correspondence
explain why the two finite sums at N16 involve different quadratic
characters. No arrow from the infinite real sum to the finite sums
is intended. Their common input is a period germ with its derivatives.
\clearpage
\section*{The six-line model and its extensions}
\noindent The first diagram follows a sequence of coefficients. Here the
starting object is a geometric model. Dashed boxes refer to earlier work.
Arrows describe constructions and comparisons. The roman numbers
locate the developments in the companion studies.
\begin{center}\input{branches}\end{center}

\noindent\textbf{Uniformization.}
Doran's local ramification test \cite{Dor} explains when a rational
substitution still admits a meromorphic inverse on the upper half-plane.
In III the seven groups require a further congruence check. The triangle
group of signature $(2,4,\infty)$ in Babei et al.\ \cite{Bab} gives a
level-two reference for the cubic substitution $X_2=u^3/(1+12u)$.

\medskip\noindent\textbf{Isogenies and the two moduli problems.}
The six-line quotient $Y$ of Section~\ref{sec:trinomial-k3} has a model
studied by Hosono et al.\ \cite{HLTY,HLY}. In the general configuration
Clingher, Malmendier and Shaska \cite{CMS} associate to $Y$ a partner $X$
with a primitive $M=H\oplus E_7(-1)^2$ polarization, where $H$ is the
integral hyperbolic plane. Their duality concerns moduli of elliptic K3
surfaces and heterotic compactifications with two Wilson lines.
Our map of degree four from $S$ to $Y$ factors through three intermediate
surfaces. Equal rational periods do not transfer an integral marking to
$S$. Study VII tests it on $S$ separately. Study XI adds a marking, four fibre choices and Wilson coordinates.

\medskip\noindent\textbf{More factors.}
Replace three pairs of branch lines by $d$ pencils of hyperplanes
$X_i=a_{ij}X_{i+1}$ with cyclic indices. For $d\ge4$ two successive pairs
already give four linear forms in three variables. Thus one must handle
a special incidence locus of $E(d,m)$, where $m$ counts all hyperplanes.
VIII studies the character periods on a toric compactification.
IX explains why their finite-field counts need a boundary correction.
On the reciprocal divisor, the equation defining the conic in VII
extends to all dimensions. For four pairs the period space splits
into ranks ten and two. X identifies the smaller part with the
Tate twist of an elliptic variation, generated by the first normal
derivative. This connects the moment calculation to Frobenius.
\clearpage

%% file: programme.tex
\begin{tikzpicture}[block/.style={base,text width=40mm,minimum height=12mm},result/.style={block,line width=.85pt,fill=black!6}]
\node[result] (A) at (0,0) {\dual{Universal generating\\function $\mathcal G$}{Generatriz universal\\$\mathcal G$}};
\node[block] (B) at (-2.45,-1.82) {\dual{Products of trinomials}{Productos de trinomiales}};
\node[block] (C) at (4.95,-1.82) {\dual{Multivariate\\binomial series}{Series binomiales\\multivariadas}};
\node[block] (D) at (-4.95,-3.64) {\dual{Moments and real cycles}{Momentos y ciclos reales}};
\node[block] (E) at (0,-3.64) {\dual{K3 surfaces}{Superficies K3}};
\node[block] (F) at (4.95,-3.64) {\dual{Mirror coordinates}{Coordenadas espejo}};
\node[result] (G) at (-4.95,-5.46) {\dual{Real-cycle corrections}{Correcciones del\\ciclo real}};
\node[block] (H) at (0,-5.46) {\dual{$E(n,m)$ at $(3,6)$}{$E(n,m)$ en $(3,6)$}};
\node[block] (I) at (-4.95,-7.28) {\dual{Continuation\\and CM branches}{Continuaci\'on y ramas CM}};
\node[block] (J) at (0,-7.28) {\dual{Picard ranks 19 and 20}{Rango de Picard 19 y 20}};
\node[block] (K) at (0,-9.10) {\dual{Lattices and\\quadratic forms}{Redes y formas\\cuadr\'aticas}};
\node[result] (L) at (-4.95,-10.92) {\dual{Series for $1/\pi$ and N16}{Series para $1/\pi$ y N16}};
\node[block] (M) at (4.95,-5.46) {\dual{Multivariate Frobenius}{Frobenius multivariado}};
\node[block] (N) at (4.95,-9.10) {\dual{Hecke operators}{Operadores de Hecke}};
\node[result] (O) at (4.95,-10.92) {\dual{Supercongruences}{Supercongruencias}};
\node[result] (P) at (4.95,-12.74) {\dual{$p$-adic limits}{L\'imites $p$-\'adicos}};
\foreach \u/\v in {A/B,A/C,B/D,B/E,C/F,D/G,E/H,F/H,G/I,H/J,J/K,K/L,I/L,F/M,J/N,M/N,N/O,O/P}
  \draw[arr] (\u)--(\v);
\end{tikzpicture}

%% file: branches.tex
\begin{tikzpicture}[l/.style={base,text width=40mm,minimum height=14mm},claimbox/.style={l,line width=.85pt,fill=black!6},refbox/.style={l,dashed,draw=citeblue,fill=citeblue!3}]
\node[refbox] (Dor) at (-5,0) {Doran\\Picard--Fuchs};
\node[refbox] (Ho) at (0,0) {Hosono, Lian, Takagi\\\dual{and}{y} Yau, $E(n,m)$};
\node[refbox] (Cms) at (5,0) {Clingher, Malmendier\\\dual{and}{y} Shaska};
\node[l] (mod) at (-5,-2.1) {\dual{III. Seven uniformizing\\groups}{III. Siete grupos\\uniformizantes}};
\node[l] (Y) at (0,-2.1) {\dual{II. Six-line K3 surface\\$Y$ from $S$}{II. Superficie K3 de seis\\rectas $Y$ desde $S$}};
\node[l] (X) at (5,-2.1) {\dual{VII. Partner $X$\\and its lattice $M$}{VII. Superficie $X$\\y su red $M$}};
\node[refbox] (Bab) at (-5,-4.2) {\dual{Babei et al.\\Ramanujan--Sato}{Babei y cols.\\Ramanujan--Sato}};
\node[claimbox] (Z) at (0,-4.2) {\dual{VII. Three towers}{VII. Tres torres}\\$S\dashrightarrow Z_i\dashrightarrow Y$};
\node[claimbox] (mark) at (5,-4.2) {\dual{VII. Primitive embedding\\test on $S$}{VII. Inmersi\'on primitiva\\en $S$}};
\node[l] (cub) at (-5,-6.3) {\dual{III. Level-two cubic\\substitution}{III. Sustituci\'on c\'ubica\\de nivel dos}};
\node[l] (cyc) at (0,-6.3) {\dual{VIII. Cyclic arrangements\\in $E(d,m)$}{VIII. Configuraciones\\c\'iclicas en $E(d,m)$}};
\node[refbox] (str) at (5,-6.3) {\dual{F-theory and heterotic\\moduli in dimension eight}{Teor\'ia F y m\'odulos\\heter\'oticos en dimensi\'on 8}};
\node[claimbox] (per) at (0,-8.4) {\dual{VIII. Hodge numbers\\and period rank}{VIII. N\'umeros de Hodge\\y rango de per\'iodos}};
\node[claimbox] (pt) at (5,-8.4) {\dual{IX. Character sums\\and boundary terms}{IX. Sumas de caracteres\\y t\'erminos de borde}};
\node[l] (con) at (-5,-8.4) {\dual{VII. Conic equation\\and reciprocity}{VII. Ecuaci\'on de la\\c\'onica y reciprocidad}};
\node[claimbox] (der) at (-5,-10.5) {\dual{X. Normal derivative\\of a Legendre product}{X. Derivada normal de\\un producto de Legendre}};
\node[claimbox] (spl) at (0,-10.5) {\dual{X. Hodge splitting}{X. Descomposici\'on}\\$12=10+2$};
\node[claimbox] (ell) at (5,-10.5) {\dual{X. Elliptic curve\\and Frobenius factor}{X. Curva el\'iptica y\\factor de Frobenius}};
\foreach \u/\v in {Dor/mod,Ho/Y,Cms/X,Y/X,Y/Z,X/mark,Z/mark,Bab/cub,cyc/per,cyc/pt,cyc/con,con/der,der/spl,per/spl,spl/ell,pt/ell}
 \draw[arr] (\u)--(\v);
\draw[arr] (mod.east) -- ++(.22,0) |- (cub.east);
\draw[arr] (Y.west) -- ++(-.22,0) |- (cyc.west);
\draw[arr] (X.east) -- ++(.3,0) |- (str.east);
\end{tikzpicture}

%% file: reading.tex
\section*{The geometric and arithmetic extensions}
\begin{center}\input{fronts}\end{center}
\noindent Dashed boxes denote open extensions here. The four survey maps have respectively 16, 18, 16 and 18 nodes and 18, 19, 17 and 18 arrows. The proof diagram in Section 2 has 12 nodes and 12 arrows. The totals of 80 and 84 count repeated objects each time they are drawn.

\medskip\noindent\textbf{Reading the arrows.}
Fix $m$ ordered hyperplanes in $\mathbb P^{n-1}$ and weights for the torus quotient. The transportation charts of XIII compare homogeneous systems. Scalar descent requires a stabilizer test. Restrict to cyclic pairs and take $d=3$ to obtain the six lines. Passing to the marked partner and choosing a fibre with section gives the four constructions in XI. Different choices can have different enhanced roots at the same point.

\medskip\noindent For $d\ge4$ take the reciprocal locus of the cyclic family.
The normal derivative selects a variation two degrees lower after a Tate twist. XII constructs a correspondence to a double cover of a product of $d-3$ projective lines. XV studies the projector supplied by a nonzero elliptic correspondence. The angular average of the same Legendre products gives a second construction in XIV. A tree coefficient recovers the first residue and a formal group gives the elliptic recurrence. The arrow from ranks to blocks starts with the elliptic case. The comparison below slope one now extends to the regular reciprocal locus in every $d\ge4$.
\clearpage
\section*{Which evaluations occur in the public grid?}
The sixteenth member of \cite[Theorem C]{SL} is Sun's VII7 alongside N1--N15. N16 was a further numerical observation. Its proof in \emph{First-moment corrections and CM evaluations on seven real families of trinomial series} (I+, Corollary B) uses the second real component. Write $\tau=i\sqrt{N/\ell}$ on the original component of level $\ell$. The sign chooses the inverse near the cusp.
\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
Label & Proof & Grid key or reason for absence\\\midrule
N1, N2 & \cite[Theorem C]{SL} & Before the starting values\\
N3 & same & VII-14b, $5,+$\\
N4, N5 & same & Earlier negative root, other ray resp.\\
N6 & same & VII-2a, $11,+$\\
N7, N8 & same & VII-2b, $29,+$ and $65,+$\\
N9 & same & Below the positive cutoff\\
N10, N11 & same & VIII-6, $13,+$ and $17,+$\\
N12 & same & Below the negative cutoff\\
N13 & same & VIII-6, $17,-$\\
N14 & same & IX-6, $10,+$\\
N15, Sun VII7 & same & Before the starting values\\
N16 & I+, Corollary B & Second component, $x=9/7$\\
VII-2a, $9,+$ & I+, exact specialization & VII-2a, $9,+$\\
Sun VII2 & I+, exact specialization & VII-2a, $15,+$\\\bottomrule
\end{tabular}
\end{center}
\noindent The \href{https://github.com/sapinedamo/supercongruences-atlas/tree/6daf5c1e544eb00b7dfa8d9a7533da76f64933b3/catalog/seven-lines}{Seven Lines directory of the Supercongruences Atlas} records 3,637 numerical rows on eleven branches. The grid proposition of I+ defines the algebraic inverse images, shifts and right sides before rounding and includes interval checks. The positive grid value $N=16$ on VIII-6 is different from N16. Study XVI, Theorem 10.1, separates 7,302 normalized sequences in the extended selection of 7,308 presentations. The \href{https://github.com/sapinedamo/supercongruences-atlas/tree/7eef4391721ea52598e247036ce3455978398a38/catalog/seven-lines/evaluations}{expanded equation index} records public sources, draft locations and direct checks. Equivalence under general transformations remains open. The separate Pi Atlas comparison in I+ tests rates and normalized coefficients, leaving possible changes of variables open.
\clearpage

\input{continuation}

%% file: fronts.tex
\begin{tikzpicture}[box/.style={base,text width=40mm,minimum height=12mm},deep/.style={box,line width=.85pt,fill=black!6},opn/.style={box,dashed,draw=citeblue}]
\node[deep] (a) at (0,0) {\dual{XIII. Weighted $E(n,m)$\\and toric charts}{XIII. $E(n,m)$ ponderado\\y cartas t\'oricas}};
\node[box] (b) at (-4.93,-1.95) {\dual{$E(3,6)$ and the\\six-line double plane}{$E(3,6)$ y el plano doble\\de seis rectas}};
\node[box] (c) at (0,-1.95) {\dual{Cyclic pencils in\\$E(d,2d)$}{Haces c\'iclicos en\\$E(d,2d)$}};
\node[box] (d) at (4.93,-1.95) {\dual{XIII. Walls and\\small resolutions}{XIII. Muros y\\resoluciones peque\~nas}};
\node[box] (e) at (-4.93,-3.90) {\dual{XI. Marked partner\\and Narain periods}{XI. Superficie marcada\\y per\'iodos de Narain}};
\node[box] (f) at (0,-3.90) {\dual{Reciprocal locus\\and normal derivative}{Lugar rec\'iproco y\\derivada normal}};
\node[box] (g) at (4.93,-3.90) {\dual{Legendre products\\and angular average}{Productos de Legendre\\y promedio angular}};
\node[deep] (h) at (-4.93,-5.85) {\dual{XI. Four frames\\and Wilson lines}{XI. Cuatro fibraciones\\y l\'ineas de Wilson}};
\node[deep] (i) at (0,-5.85) {\dual{XII. Ruled cycle\\and quadratic chain}{XII. Ciclo reglado\\y cadena cuadr\'atica}};
\node[box] (j) at (4.93,-5.85) {\dual{XIV. Tree coefficient\\and formal group}{XIV. Coeficiente del\\\'arbol y grupo formal}};
\node[opn] (k) at (-4.93,-7.80) {\dual{Global backgrounds and\\physical spectra}{Modelos globales\\y espectros f\'isicos}};
\node[deep] (l) at (0,-7.80) {\dual{$d=4,5,6$\\ranks $2,7,14$}{$d=4,5,6$\\rangos $2,7,14$}};
\node[deep] (m) at (4.93,-7.80) {\dual{XIV. Aligned blocks\\modulo $p^{2r}$}{XIV. Bloques alineados\\m\'odulo $p^{2r}$}};
\node[box] (n) at (-4.93,-9.75) {\dual{XV. Elliptic Chow\\projector}{XV. Proyector el\'iptico\\de Chow}};
\node[opn] (o) at (0,-9.75) {\dual{Full image and cycles\\in higher dimensions}{Imagen y ciclos en\\dimensiones superiores}};
\node[deep] (p) at (4.93,-9.75) {\dual{X, XIV. Slopes below\\one for $d\ge4$}{Pendientes menores\\que uno, $d\ge4$}};
\foreach \u/\v in {a/b,a/c,a/d,b/e,c/f,f/g,e/h,f/i,g/j,h/k,i/l,i/j,j/m,l/m,l/n,l/o,m/p} \draw[arr] (\u)--(\v);
\end{tikzpicture}

%% file: continuation.tex
\section*{From a choice of lift to a testable invariant}
The arrows below separate two uses of the same rational parameter. On the left one keeps a lift in the upper half-plane. On the right one reduces the fibre and counts over extensions. The dashed box is the common geometric input of both constructions. The centre follows a characteristic-zero cycle through the rank-seven case.
\begin{center}
\begin{tikzpicture}[box/.style={base,text width=40mm,minimum height=12mm},result/.style={box,fill=black!5},gap/.style={box,dashed,draw=citeblue}]
\node[result] (a) at (0,0) {Marked period\\and chosen cycle};
\node[box] (b) at (-4.9,-2) {I+. Real lift\\and multiplier};
\node[box] (c) at (0,-2) {XII. Ruled\\correspondence};
\node[box] (d) at (4.9,-2) {IX, X. Extension\\field traces};
\node[box] (e) at (-4.9,-4) {XVI. Fixed field\\and common fields};
\node[box] (f) at (0,-4) {XV. Seven-slot\\orientation};
\node[result] (g) at (4.9,-4) {X. Two reciprocal\\polynomials};
\node[result] (h) at (-4.9,-6) {III. Primitive form\\and K3 determinant};
\node[gap] (i) at (0,-6) {Two curves and a\\K3 comparison};
\node[box] (j) at (4.9,-6) {XIV. Height and\\formal polynomial};
\node[box] (k) at (-4.9,-8) {XI. Integral action\\on a modular cover};
\node[result] (l) at (4.9,-8) {X, XIV. Equality of\\slope $<1$ factors};
\node[result] (m) at (0,-8) {XV. Two traces and\\the determinant};
\node[box] (n) at (-3,-10) {XV. Generic square\\and Chow retraction};
\node[box] (o) at (2.46,-10) {XVII. Integral\\volume ideal};
\node[result] (p) at (-4.85,-12) {XV. Products of\\any length};
\node[result] (q) at (0,-12) {XVII. Dyadic\\cycle bounds};
\node[result] (r) at (4.85,-12) {X. All lengths\\and fibre sizes};
\draw[arr] (m)--(o);
\draw[arr] (n)--(p);
\draw[arr] (o)--(q);
\draw[arr] (g.east) -- ++(.36,0) |- (6.4,-10.95) -| (r.north);

\draw[arr] (i.south west) -- ++(-.35,-.4) |- (n.north);
\foreach \u/\v in {i/m,a/b,a/c,a/d,b/e,c/f,d/g,e/h,f/i,h/k,j/l} \draw[arr] (\u)--(\v);
\draw[arr] (g.east) -- ++(.19,0) |- (l.east);
\draw[arr] (d.south west) -- ++(-.36,-.35) |- (j.west);
\end{tikzpicture}
\end{center}
\small
\noindent\textbf{Left.} For a CM equation $L\tau^2+M\tau+N=0$ the discriminant is $M^2-4LN$. Study XVI counts this height. Study III shows how the content of one covector changes it on the surface. XI computes the levels and boundary components. VII determines all intermediate indices from the parity of a primitive relation. The height orderings in the two counts differ.

\medskip\noindent\textbf{Centre.} The orientation character uses sixteen transversal factors. XV, Theorem 12.1, reconstructs the geometric source following the quadratic-locus strategy of OpenAI. Theorem 11.2 specializes the eightfold volume and contracts a divisor. Theorem 15.1 specializes weight-one factors first. Both give the sevenfold volume. The projected square in XV, Section 16, supplies the additional Kimura argument for equality with the signed line. Sections 17--18 specialize through products of curves, keeping the twists. XVII computes the ideal at every prime. Its geometric arrow uses only divisibility for algebraic cycles.

\medskip\noindent\textbf{Right.} X and XIV give all slopes below one from the ordinary blocks under the indicated good-reduction and noncollision conditions. Two examples at seven have identical blocks but different middle roots. X, Section 8, recovers the entire smaller factor by additional angular coefficients or exact extension counts. X, Sections 9--10, resolves the residual intersection for all lengths with transverse torus equations. The full trace comparison, beyond the slope bound alone, gives the cohomological degrees.
\normalsize
\clearpage
\section*{Three distinctions in reading the series}
\noindent\textbf{Length of a middle product.}
Suppose a correspondence is already a sum of composites through
products of curves over the geometric generic point. The middle
curves can degenerate together. In XV, Section 18, the strata
of an ordered model supply the factors that can replace them.
A missing factor is replaced by a projective line with complementary
point and fundamental classes. The composite therefore keeps both
codimensions. Specialization concerns an existing Chow identity.
A splitting of Hodge structures alone cannot be used as the input.
The bound on the number of terms uses a rational projector.

\medskip\noindent\textbf{Length of an integral tensor.}
In XVII the cutoff counts the slots of each initial tensor. The
number of subsequent contractions is unrestricted. At two the
least valuation of a norm can exceed that of a pairing by one.
The exact invariant-lattice formula accounts for the resulting
loss and for two isolated volume tensors in even rank. To use
the formula for K3 surfaces we keep the entire second cohomology
until the last map. Whether integral algebraic classes realize
the full image is a further question.

\medskip\noindent\textbf{Length of a residual word.}
For $d$ rows the residual intersection has dimension $d-3$.
The model in X is obtained by blowing up the ambient product
along two cuts with a zero entry between them. Each local
operation removes a common factor of both equations. A
resolution can have no exceptional divisors and still fail
the dimension inequalities of intersection cohomology.
This first happens at seven rows for the strict inequality and
at ten for the weak one. The comparison with any other smooth
crepant resolution uses the vanishing order of a top form.
The point counts over finite fields keep the assumptions of
the trace comparison. They do not furnish cycle projectors.

\medskip\noindent\textbf{Further questions.}
A concrete equation for the generic sevenfold cycle and its
least degree, an explicit Chow comparison for the reciprocal
factor, and integral algebraicity at the tensor bound remain
separate problems. On the analytic side, the list of normalized
series in XVI does not decide equivalence under arbitrary
transformations. On the geometric side, the marked moduli
description in XI leaves the compactification and its
physical spectrum to be specified.
\clearpage

%% file: phases.tex
\subsection{Three independent phases and both signs}
The bounds used in Corollary~\ref{cor:effective} also apply to
unequal factors. This gives a way to prescribe continuous ranges
of real limiting coefficients, subject to rational angles.

\begin{theorem}\label{thm:threephases}
Let $r_1,r_2,r_3\in\mathbb Q\cap[0,1/3]$ with at most one zero,
$e\in\{0,1\}$ and $N\in\mathbb Q$, $N\ge9$. Put
\[
 \theta_j=\pi r_j,\quad \sigma=e/2+i\sqrt N,\quad
 s=\exp(2\pi i\sigma),\quad v_0=8s\prod_j\cos\theta_j .
\]
Take the solution of \eqref{eq:iter} in its small polydisc, now
with these three angles, $u_j=(4\cos^2\phi_j)^{-1}$ and
$v=v_0\exp z$. It is unique there. Then $u_j,v,\alpha,C$ are
real algebraic, $(-1)^ev>0$, $C>0$ and
\[
 \sum_{n\ge0}(n-\alpha)v^n
 T_n(1,u_1)T_n(1,u_2)T_n(1,u_3)=C/\pi ,
\]
where $\alpha,C$ are given by \eqref{eq:effective}. The convergence
is absolute for both signs. The triple of limiting $u_j$ as
$N\to\infty$ ranges over a dense subset of $[1/4,1]^3$.
\end{theorem}

\begin{proof}
Prescribe $q_j=e^{-2\pi i r_j}$ and
$q_v=s\exp(i\sum_j\theta_j)$. With the logarithm of $s$ chosen
to have imaginary part $\pi e$, the target coordinates are
$t=(e+2i\sqrt N,-r_1,-r_2,-r_3)$. Taking logarithms and using
$2h_0+e_0=\log u_j$ separately for each factor gives exactly
\eqref{eq:iter}. In $\delta_0$ the logarithm of $v$ has been
subtracted before estimating. Changing the sign of $v_0$ therefore
has no effect on any of the absolute bounds.

In more detail, $|\cos\phi_i|>\!0.48$ and $|\tan\phi_i|<2$
on each enlarged disc for every centre in $[0,\pi/3]$.
The same majorants hold with $|v|<8\cdot10^{-8}$.
The bound on the angular rows of the scaled Jacobian is $0.01$
and that on the last row is $0.62$, independently of the centres.
The image lies in the smaller polydisc, so iteration and local
invertibility follow. Each $e_n$ is imaginary and $2h_n+e_n$ is
real for real angles on these branches, giving a real iteration
also when $v<0$. If $\theta_i=0$, iteration keeps $\phi_i=0$.
Otherwise $|\delta_i|\le0.005|\phi_i|$ on the real interval from
zero by the same derivative estimate at fixed $v$, and the solution
has $\phi_i>0$. Thus we remain on the regular locus, allowing only
the designated binomial face. The bound $64|v|<1$ controls all
critical products and yields absolute convergence. It also gives
$f>0$ from the geometric error bound. The deformation obtained by
decreasing $|s|$ stays in the continued cusp chart.

Since $\sigma$ is imaginary quadratic, the local inverse and the
Picard argument of Theorem~\ref{thm:trinrays} give algebraic parameters
and Picard number twenty. The imaginary part of $t$ is unchanged
by $e$. Thus \eqref{eq:nonzero} gives \eqref{eq:effective}, and
Theorem~\ref{thm:intrinsic} gives algebraicity independently of
the analytic construction of these constants. Lastly,
$u_j\to(4\cos^2\theta_j)^{-1}$ and rational triples in the interior
are dense. This proves the last assertion.
\end{proof}

\paragraph{A choice without repeated factors.}
For $(r_1,r_2,r_3)=(1/7,1/5,1/3)$ and $N=19/2$ the construction
gives two series with opposite base signs. Neither requires a
binomial factor. The constants in this description are specified
by the unique convergent solution. Finding their minimal polynomials
or reducing them to short radicals is a separate task.
The new freedom in the $r_j$ does not prove inequivalence under
modular transformations. The integral intersection lattice gives a
stronger invariant in some cases, as studied in the companion work
on integral lattices.